\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Toral generation questions for compact quantum groups}
\author{Teo and Astra}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study whether compact quantum groups are generated by their tori, and whether liberation can be obtained by enlarging one or several tori. We give positive results and counterexamples for both these questions, with particular attention to the symmetry groups of finite graphs, where positive results seem quite tricky to obtain.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
For a classical compact matrix group, each element belongs to a closed abelian subgroup, namely the closure of the cyclic group it generates. In a unitary basis adapted to the element, this subgroup is diagonal. For a compact quantum group $G\subset U_N^+$ the same change of basis produces a group dual $T_Q(G)$ for every $Q\in U_N$. These are the standard tori of \cite{bbd,bp}. We write
\[
 G_{tor}=\langle T_Q(G)\mid Q\in U_N\rangle
\]
for the closed quantum subgroup that they generate. Thus $G$ and $G_{tor}$ have the same tori. The toral generation question asks whether they are equal. It is a fourth question alongside the character, amenability and growth questions studied in \cite{bp,008}.

Already for a connected compact matrix quantum group the fourth question can have a negative answer. In the example of \cite{008} coming from a tetrahedral action on $U_2^+$, the whole family of tori lies in a single proper group dual. There is also a connected example in \cite{008} generated by $2$ tori on which the same nonzero virtual character vanishes. Our first result computes the generated subgroup for the ordinary crossed products with classical base.

\begin{introthm}
Let a finitely generated discrete group $D$ act by automorphisms on a compact Lie group $K$, and put $C(G)=C(K)\rtimes D$. We have
\[
 C(G_{tor})=C(L)\rtimes D,
\]
where $L$ is the closed subgroup of $K$ generated by all its $D$-invariant closed abelian subgroups.
\end{introthm}

For $K=SU_2$, the answer depends on the number of invariant unoriented axes in its Lie algebra. The possibilities for $L$ are the center, one circle, and $SU_2$. For the corresponding actions on $U_2^+$ we obtain the scalar circle, one free torus, and $U_2^+$ itself. The Kac--Paljutkin example of \cite{031} shows that even twisting need not restore toral generation. We determine exactly when twisting works for the projective actions on $U_2^+$.

\begin{introthm}
Let $\rho:D\to PU_2$ be a projective representation of a finitely generated discrete group, with unitary lifts $R_d$ and multiplier $c_\rho$. Form the crossed product of $U_2^+$ by the action $s_du s_d^*=R_d^*uR_d$. It has a unitary dual $2$-cocycle twist generated by its tori precisely when
\[
 [c_\rho]=\big[(d,e)\to(-1)^{b(d)a(e)}\big]\quad\text{in }H^2(D,\mathbb T)
\]
for some homomorphisms $a,b:D\to\mathbb Z_2$.
\end{introthm}

For the tetrahedral action of $\mathbb Z^3\rtimes\mathbb Z$ from \cite{008}, the commutator of two unitary lifts rules out every multiplier in this formula. In fact every twist of that crossed product is isomorphic to the original. The same commutator gives an example with classical base $SU_2$ in which every twist fails toral generation, even though the quantum group is connected and its discrete dual has polynomial growth.

Our second question starts with a classical matrix group and enlarges its diagonal torus. Write $T_N^+=\widehat{\mathbb Z_2^{*N}}$ for the free real diagonal torus, and $\mathbb T_N^+=\widehat{\mathbb F_N}$ for its complex counterpart. For a compact $K\subset U_N$ put $E=\langle K,\mathbb T^N\rangle$. Its identity component is a product of full unitary groups on coordinate blocks $B$, and its component group $P$ permutes the blocks. We use $\widehat *$ for the compact quantum group whose coefficient algebra is a free product. In the following formula $P$ acts by permuting equally sized factors.

\begin{introthm}
For every compact $K\subset O_N$, with blocks and permutation group obtained from $E=\langle K,\mathbb T^N\rangle$, we have
\[
 \langle K,T_N^+\rangle
 =\big(\mathop{\widehat *}_{B} O_{|B|}^+\big)\rtimes P.
\]
For every compact $K\subset U_N$, adjoining $\mathbb T_N^+$ gives the same formula with $U_{|B|}^+$ on the blocks.
\end{introthm}

The real half-liberation admits a description using the same classical group $E$. Write $T_N^*\subset T_N^+$ for the torus obtained by imposing $abc=cba$ on its diagonal generators. For a conjugation-stable $E\subset U_N$, write $[E]$ for the orthogonal quantum group of Bichon and Dubois-Violette \cite{bdvhalf}, with coordinates $z_{ij}s$ in $C(E)\rtimes\mathbb Z_2$, where $s$ implements complex conjugation.

\begin{introthm}
For every compact $K\subset O_N$ we have
\[
 \langle K,T_N^*\rangle=[\langle K,\mathbb T^N\rangle].
\]
Its classical subgroup is $E\cap O_N$, which is also the classical subgroup of $\langle K,T_N^+\rangle$.
\end{introthm}

Thus adjoining a torus can enlarge even the classical group one started with. There is a second possibility. For the signed permutation group $H_N$, the classical part stays equal to $H_N$, but the diagonal construction gives a proper subgroup of $H_N^+$ as soon as $N\geq3$. A Fourier change on $2$ coordinates detects the difference. At the other extreme the quantum automorphism group of $\mathbb C\oplus M_2(\mathbb C)$ has exactly the same embedded tori as its proper classical subgroup, even after every change of basis. For $S_N$ the ordinary diagonal is trivial. In this case one Fourier torus on $4$ coordinates suffices, together with $S_N$, to give $S_N^+$ in every degree $N\geq4$.

For a finite simple graph $X$, let $G(X)$ and $G^+(X)$ be its classical and quantum automorphism groups. Fourier transformation on disjoint cycles of vertices gives tori inside $G^+(X)$. Do these tori, together with $G(X)$, generate $G^+(X)$?

\begin{introthm}
For every complete bipartite graph $X$, there is a Fourier torus $T$, obtained by Fourier transformation on disjoint pairs of vertices, such that
\[
 G^+(X)=\langle G(X),T\rangle.
\]
At most four pairs are needed.
\end{introthm}

For trees whose automorphism group is a $2$-group, Fourier tori on pairs of vertices likewise generate the full quantum symmetry group. This includes complete binary trees of arbitrary height.

The choice of Fourier blocks matters. Using the system of involutions in $A_7$ from \cite{drs}, we obtain a graph on $568$ vertices for which every cyclic-block Fourier torus is trivial, while one torus on Klein four blocks and fixed vertices gives the full nontrivial quantum group. One might then try all finite abelian Fourier blocks. The next result gives the limit of this approach.

\begin{introthm}
There exists a finite connected simple graph $X$ for which
\[
 G^+(X)_{tor}\subsetneq G^+(X).
\]
In fact, $X$ has two distinct vertices in the same quantum orbit, both fixed by every torus.
\end{introthm}

This graph has $836$ vertices and comes from an incidence system on $K_{4,4}$ over $\mathbb F_3$, with no scalar solution and with an operator solution by Slofstra and Zhang \cite{sz}. The pointwise stabilizer of the two vertices is itself a Fourier torus. An operator solution exchanges the vertices in a representation of the universal magic matrix. A group dual making the same exchange would produce a classical permutation and hence a scalar solution. For the twisted icosahedron and dodecahedron of \cite{036}, viewed as quantum graphs in the sense of \cite{033}, the obstruction goes further. All tori are classical and generate a subgroup of order $24$ inside a quantum group of order $120$.

The paper is organized as follows. In Section~1 we compute the subgroup generated by the tori for crossed products, and in Section~2 we study how this subgroup changes under twisting. In Section~3 we enlarge the diagonal torus of a compact matrix group. In Section~4 we pass to Fourier bases for quantum permutations and reflections. Section~5 gives positive results for ordinary graphs, and Section~6 uses vertex orbits to construct counterexamples. In Section~7 we turn to quantum graphs and the twisted Platonic solids.

\section{The group generated by the tori}

The original motivation for the standard tori was to restrict representations to subgroups where all irreducibles have dimension one. In the quantum case these subgroups are dual to discrete groups. We work with compact matrix quantum groups in the sense of Woronowicz \cite{wcmp}, using the universal coordinate algebra $C(G)$ and its dense Hopf $*$-algebra $\mathcal R_G$ of representative functions. A quantum subgroup corresponds to a surjective Hopf $*$-map on these polynomial algebras.

\begin{defn}
For $G\subset U_N^+$ with fundamental matrix $u$, the standard torus in the basis $Q\in U_N$ is given by
\[
 C(T_Q(G))=C(G)\big/\langle (QuQ^*)_{ij}=0\mid i\ne j\rangle.
\]
We call the indexed family of these embedded subgroups the skeleton of the given embedding.
\end{defn}

The diagonal coefficients in the quotient are group-like unitaries, so $T_Q(G)$ is a group dual. Conversely, every finite dimensional unitary representation of a group dual decomposes into weight spaces indexed by group elements. A basis of these spaces diagonalizes the restriction of $u$. This proves that every group-dual subgroup lies in some $T_Q(G)$, as in \cite{bbd}. In particular $G_{tor}$ is intrinsic.

\begin{prop}\label{skeleton}
The subgroup $G_{tor}$ is the largest subgroup of $G$ generated by group duals. It is also the smallest embedded subgroup with the skeleton of $G$. More precisely, for $H\subset G$ we have
\[
 T_Q(H)=T_Q(G)\ \text{for all }Q
 \quad\Longleftrightarrow\quad G_{tor}\subset H.
\]
Here both skeletons are taken with the same fundamental matrix restricted from $G$.
\end{prop}
\begin{proof}
Imposing the off-diagonal relations after restriction gives $T_Q(H)=H\cap T_Q(G)$. Equality at every $Q$ is therefore equivalent to containing every standard torus. Conversely each group dual in $H$ is a group dual in $G$, which proves the first assertion as well.
\end{proof}

For a classical matrix group $K$, diagonalizing each element gives $K_{tor}=K$. A group dual is its own torus in an adapted basis. Arbitrary joins of torally generated groups are torally generated. In particular $G_{tor}$ contains the full classical subgroup $G_{\rm class}$, defined by abelianizing $C(G)$. The abelianization of $C(T_Q(G))$ also gives precisely $C(T_Q(G_{\rm class}))$, since the two sets of defining relations can be imposed in either order. Thus the classical torus specifies the abelianization of its marked discrete group. A liberation must also specify which relations the generators retain.

We recall the Tannakian generation criterion in a form adapted to a prescribed family of tori. If $v$ is a word in $u,\bar u$, use $Q,\bar Q$ on the corresponding factors for a change of basis. Write $A_Q$ for the matrix of a map in these bases. In a diagonal basis, index a tensor basis vector $e_i$ by its word $g_i$ in the diagonal entries, using inverse letters on conjugate factors.

\begin{prop}
Let $H\subset U_N^+$ contain a classical group $K$, and let $\mathcal F\subset U_N$. Then $H=\langle K,T_Q(H)\mid Q\in\mathcal F\rangle$ precisely when for every pair of tensor words $v,w$, the following entry condition characterizes $\operatorname{Hom}_H(v,w)$ among the $K$-intertwiners $A$. In the tensor bases for each $Q\in\mathcal F$ one must have
\[
 (A_Q)_{ji}=0\quad\text{whenever }g_j\ne g_i
\]
in the marked discrete group of $T_Q(H)$.
\end{prop}
\begin{proof}
On the two diagonal tensor powers the intertwining equation is $(A_Q)_{ji}g_i=g_j(A_Q)_{ji}$. The category of the generated subgroup is the intersection of the concrete intertwiner spaces of the generators, by Woronowicz duality \cite{wtk}. This proves the equivalence.
\end{proof}

This test uses the actual linear spaces in a fixed dimension. In particular, replacing an intersection of spans of partition maps by the span of the common partitions requires a separate argument. As a small illustration, for $N\leq3$ one has $\langle O_N,S_N^+\rangle=O_N$ since $S_N^+=S_N$. In the orthogonal easy category removal of crossings gives $O_N^+$, already nonclassical for $N=2$ by its diagonal torus. Joining a classical group with $S_N^+$ therefore does not implement that rule in every dimension.

Let $D$ act by $\alpha$ on $K$ as in Theorem A. Write $s_d$ for the canonical group-like unitaries, with $s_d f s_d^*=f\circ\alpha_{d^{-1}}$. For each invariant closed subgroup $A\subset K$ we have an equivariant restriction
\[
 C(K)\rtimes D\longrightarrow C(A)\rtimes D.
\]
When $A$ is abelian, the target is $C^*(\widehat A\rtimes D)$. The action on $\widehat A$ is induced by precomposition with $\alpha_{d^{-1}}$.

\begin{thm}\label{cross}
Let $L$ be the closed subgroup of $K$ generated by all the $D$-invariant closed abelian subgroups. The restriction
\[
 C(K)\rtimes D\longrightarrow C(L)\rtimes D
\]
is the subgroup $G_{tor}\subset G$ for $C(G)=C(K)\rtimes D$.
\end{thm}
\begin{proof}
In any group-algebra Hopf quotient, the image of $\mathcal R_K$ is both commutative and cocommutative. It is the restriction algebra of a closed abelian subgroup $A$ of $K$. Its kernel is invariant by covariance. Thus every torus factors through the restriction to one of the $A$ above, and all these restrictions are tori. This is the crossed product lemma of \cite{008}.

We check that the resulting tori generate the crossed product over $L$. In its polynomial algebra take $x=\sum_d f_ds_d$ in a Hopf $*$-ideal killed by all these restrictions. For any ordered list $A_1,\ldots,A_m$, apply their restrictions to the $m$ legs of the iterated coproduct. The result is zero. In multidegree $(d,\ldots,d)$ its coefficient is the function
\[
 (a_1,\ldots,a_m)\longrightarrow f_d(a_1\ldots a_m),\qquad a_j\in A_j.
\]
Indeed $\Delta f(a,b)=f(ab)$ on the base, and the $s_d$ are group-like. The degrees in the algebraic crossed products are linearly independent. Finite products of elements of the $A_j$ are dense in $L$, so every $f_d$ vanishes. The common kernels therefore contain no nonzero Hopf $*$-ideal in the crossed product over $L$.
\end{proof}

The simplest connected Lie group where the three possible outcomes can all be seen is $SU_2$. An axis below means an unoriented line in $\operatorname{Lie}(SU_2)=\mathbb R^3$, with $D$ acting through $SO_3$.

\begin{prop}\label{axes}
For an action on $SU_2$, the group $L$ of Theorem~\ref{cross} is given by the following table, where $T$ is the circle on the unique axis in the middle case.
\[
 \begin{array}{c|ccc}
 \text{number of invariant axes}&0&1&\text{at least }2\\[2pt]\hline
 L&\{I,-I\}&T&SU_2
 \end{array}
\]
Each possibility occurs for a finite acting group.
\end{prop}
\begin{proof}
If an abelian subgroup contains a noncentral element of $SU_2$, it lies in that element's unique maximal torus. The centralizer of the subgroup is this torus, so invariance of the subgroup makes the torus invariant. Conversely an invariant axis gives an invariant maximal torus. Two distinct such circles generate $SU_2$, since their infinitesimal directions and their bracket span its Lie algebra. Tetrahedral rotations have no invariant axis, a rotation of order $3$ has just one, and the trivial action preserves every axis.
\end{proof}

For the action of $\mathbb Z_3$, one torus detects the full norm-closed character algebra by the invariant maximal torus theorem of \cite{008}. Yet $L$ is a circle and $G_{tor}$ is proper. In the $SO_5$ example of \cite{008}, an invariant sign subgroup and an invariant circle generate the base, while every torus kills the discriminant of the defining representation. Thus either test can succeed while the other fails.

Even the passage from $SU_2$ to its adjoint group changes the answer. It matters here that finite abelian subgroups of $SO_3$ need not lie on a circle.

\begin{prop}
Let $D=\mathbb Z_3$ act by rotation through $2\pi/3$ on $SU_2$ and by the induced inner action on $SO_3$. The image of the torally generated subgroup upstairs is proper in the torally generated subgroup downstairs.
\end{prop}
\begin{proof}
Choose the axis $v=(1,1,1)/\sqrt3$, so the rotation cycles the coordinate axes. Downstairs both the circle about $v$ and the group of diagonal signs of determinant one are invariant. The latter contains the half-turn $h=diag(1,-1,-1)$. Conjugating the circle by $h$ gives the circle about $hv$, a different line. The two circles generate $SO_3$ by the Lie bracket argument. Upstairs Proposition~\ref{axes} gives just one circle in the base, whose image is the circle about $v$. Pullback along the double covering, together with the identity on the $s_d$, gives the indicated quantum quotient and its restriction.
\end{proof}

The crossed product computation also works with a quantum base. We record the result since it applies to the counterexample with free unitary base from the introduction. For a group-dual subgroup of a compact quantum group, invariance under $D$ means that the kernel of its restriction map is invariant.

\begin{thm}\label{qcross}
Let $D$ act by quantum group automorphisms on a compact matrix quantum group $K$, and assume $C(G)=C(K)\rtimes D$ is of compact matrix type. Let $L\subset K$ be generated by all the $D$-invariant group-dual subgroups of $K$. Then
\[
 C(G_{tor})=C(L)\rtimes D
\]
as an embedded subgroup given by equivariant restriction.
\end{thm}
\begin{proof}
In a torus restriction of $G$, the image of $\mathcal R_K$ is a Hopf $*$-subalgebra of a group algebra, hence the span of a subgroup. Indeed slicing the coproduct of $\sum_g c_g g$ at $g$ extracts $c_gg$. Conjugation by the image of $s_d$ makes this restriction equivariant on its kernel. Conversely every invariant group dual $A=\widehat\Gamma$ gives the torus with group $\Gamma\rtimes D$ by equivariant restriction. This proves the upper bound.

For the other inclusion let $\pi_A$ be the restriction from $L$ to $A$. The maps
\[
 (\pi_{A_1}\otimes\ldots\otimes\pi_{A_m})\Delta^{(m-1)}
\]
are jointly faithful on $\mathcal R_L$. To see this, include the empty word, giving the counit. The intersection $I$ of their kernels is a $*$-ideal stable under the antipode by reversal of words. Concatenation of words gives $\Delta I\subset I\otimes\mathcal R_L+\mathcal R_L\otimes I$, since the tensor products of two separating families separate the algebraic tensor product of the quotients. Thus $I$ is a Hopf $*$-ideal killed by every $\pi_A$, and generation of $L$ gives $I=0$. Now write $x=\sum_d f_ds_d$ in a common Hopf $*$-ideal for the crossed-product tori over $L$. In multidegree $(d,\ldots,d)$ the iterated restrictions above kill $f_d$, by the same coefficient calculation as in Theorem~\ref{cross}. Hence $x=0$.
\end{proof}

Consider a projective unitary representation $D\to PU_2=SO_3$. For lifts $U_d\in U_2$, the formula $\alpha_d(u)=U_d^*uU_d$ defines an action on the matrix of $U_2^+$. An axis is a pair of orthogonal complex lines in $\mathbb C^2$. The scalar circle below has fundamental matrix $zI_2$.

\begin{cor}\label{freeaxes}
For this action on $U_2^+$, the quantum base $L$ of Theorem~\ref{qcross} is the scalar circle when there is no invariant axis, the free diagonal torus in an adapted basis when there is exactly one, and $U_2^+$ when there are at least $2$.
\end{cor}
\begin{proof}
In an invariant group-dual quotient the matrix $u$ either has one weight, or has $2$ distinct weights on orthogonal lines. In the latter case invariance permutes the weight spaces, by linear independence of group elements. Conversely the free torus in any invariant basis of lines is itself invariant, since $D$ permutes its free generators. These are precisely the weight alternatives in \cite{008}. They settle the first two cases. For two distinct axes, the corresponding classical diagonal tori contain the scalar circle and two distinct maximal circles in $SU_2$. They generate $U_2$ by Proposition~\ref{axes} and its Lie bracket argument. Thus $L$ contains $U_2$ and a free diagonal torus. By Chirvasitu's unitary generation theorem \cite{chir} this gives all of $U_2^+$.
\end{proof}

\section{Toral generation after twisting}

A unitary dual $2$-cocycle twist is characterized up to isomorphism by a dimension-preserving unitary monoidal equivalence, by Bichon, De Rijdt and Vaes \cite{bdv}. Already among finite quantum permutations there are groups for which every twist fails toral generation. We recall the Kac--Paljutkin case.

\begin{prop}\label{finitebad}
For the $8$-dimensional Kac--Paljutkin quantum group $KP\subset S_4^+$ and every unitary dual $2$-cocycle twist $H$ one has
\[
 H_{tor}=H_{\rm class}\simeq\mathbb Z_2^2.
\]
In particular every such twist has a proper torally generated subgroup.
\end{prop}
\begin{proof}
Masuoka \cite{masuoka} proved that every cocycle deformation of the Kac--Paljutkin Hopf algebra is isomorphic to it as a Hopf algebra. Bichon and Natale \cite{bn} identify it as the $n=2$ member of the binary dihedral family. A group-algebra quotient $\mathbb C[\Lambda]$ is therefore proper since the coalgebra is not cocommutative. Its dimension divides $8$ by the Nichols--Zoeller theorem \cite{nz} applied to the dual inclusion. Thus $|\Lambda|\leq4$, so each torus lies in the classical subgroup. Conversely the classical subgroup is generated by its tori. The Hopf isomorphism identifies the character groups under convolution, since every algebra character of a finite dimensional $C^*$-algebra is a $*$-character. For $KP$ this group is the Klein four group \cite{031}.
\end{proof}

For related self-dual Hopf algebras see Andruskiewitsch and Natale \cite{an}. Mejía Castaño et al.\ \cite{mcnvw} prove the corresponding cocycle rigidity for Masuoka's self-dual examples of odd dimension $p^3$.

The obstruction passes from a compact quantum quotient to its source. In the following statement a quotient $G\to H$ means that $\mathcal R_H$ is a Hopf $*$-subalgebra of $\mathcal R_G$.

\begin{prop}\label{descent}
If a unitary dual $2$-cocycle twist of $G$ is generated by its tori, every compact matrix quantum quotient $H$ of $G$ also has a twist generated by its tori.
\end{prop}
\begin{proof}
Restrict the cocycle to $\mathcal R_H$ in the Hopf pairing description. Equivalently, restrict the associated fiber functor to the full tensor subcategory $Rep(H)$. This gives a twisted inclusion $\mathcal R_{H'}\subset\mathcal R_{G'}$. Restrict the torus maps of $G'$ to this subalgebra and take their images. Each image is a subgroup algebra by the coproduct slicing argument of Theorem~\ref{qcross}. The iterated restrictions separate $\mathcal R_{G'}$, hence also $\mathcal R_{H'}$. These images therefore give a generating family of tori of $H'$.
\end{proof}

For example, every $KP\times K$ has $KP$ as a quantum quotient, so none admits a twist generated by its tori. Connectedness excludes this particular mechanism. Theorem~\ref{tetraall} gives a connected obstruction.

A first class for which the answer is positive consists of the quantum automorphism groups of finite dimensional $C^*$-algebras $B$ with their canonical traces. Brannan, Elzinga, Harris and Yamashita \cite{behy} give the twist to $S_{\dim B}^+$, whose toral generation we recall in Section~\ref{fourier}. The $5$-dimensional example also answers the unrestricted version of the liberation question, even when every basis is available.

\begin{prop}
Let $G$ be the quantum automorphism group of $B=\mathbb C\oplus M_2(\mathbb C)$ with trace $(z,M)\to(z+2Tr(M))/5$. Its classical subgroup $K=SO_3$ is proper, and in the defining action on $B$ one has
\[
 T_Q(G)=T_Q(K)\qquad(Q\in U_5).
\]
In particular adjoining all the standard tori of $G$ to its classical subgroup still gives $SO_3$.
\end{prop}
\begin{proof}
A classical automorphism preserves the two nonisomorphic summands and acts on the matrix summand by conjugation, giving $PU_2=SO_3$. The grading lemma for this algebra in \cite{008} puts every group-dual subgroup of $G$ inside this copy of $SO_3$. Therefore $G_{tor}=SO_3$ by classical generation, and Proposition~\ref{skeleton} gives the equality of skeletons. Properness follows, for instance, from the exponential growth of the dual of $G$ proved in \cite{008}, whereas the dual of $SO_3$ has polynomial growth.
\end{proof}

For crossed products the following case comes from the skew-pairing construction of Doi and Takeuchi \cite{dt}. We give the tensor equivalence explicitly to keep track of the lifting hypothesis.

\begin{thm}\label{lift}
Let $D$ act on a compact matrix quantum group $K$ by conjugation by classical points $k_d$, where $d\to k_d$ is a homomorphism $D\to K_{\rm class}$. Then the quantum group with algebra $C(K)\rtimes D$ is a unitary dual $2$-cocycle deformation of $K\times\widehat D$. If $K$ is generated by its tori, the crossed product has a twist generated by its tori.
\end{thm}
\begin{proof}
The polynomial coalgebra is the direct sum of the subcoalgebras $\mathcal R_Ks_d$, each a copy of $\mathcal R_K$. Its representations are therefore direct sums of pairs $(V,d)$ with $V$ a unitary representation of $K$. Here $V(k)$ denotes evaluation of the coefficient matrix at a classical point $k$. On every coefficient matrix $W$, conjugation by $k_d$ acts on functions by $W\circ Ad_{k_d^{-1}}=W(k_d)^{-1}W W(k_d)$. With the coefficients written $v_{ij}s_d$, multiplication gives the tensor rule
\[
 (V,d)\otimes(W,e)
   =\big(V\otimes(W\circ Ad_{k_d^{-1}}),de\big).
\]
For the direct product the same pairs have tensor product $(V\otimes W,de)$. Take the identity on the graded spaces and intertwiner spaces from the crossed product category to the direct product category. The unitary from the ordinary tensor product to the image of the crossed tensor product is
\[
 J_{(V,d),(W,e)}=1\otimes W(k_d^{-1}).
\]
It intertwines the indicated actions of $K$ and is natural in $V,W$. On a triple $(V,d),(W,e),(Z,f)$ the two composites act on the second factor by $W(k_d^{-1})$. On the third factor the first acts by $Z(k_{de}^{-1})$. The other acts by
\[
 Z(k_e^{-1}k_d^{-1}k_e)Z(k_e^{-1})=Z(k_e^{-1}k_d^{-1}).
\]
This proves coherence, and $k_1=1$ gives the unit constraint. Thus we have a dimension-preserving unitary monoidal equivalence. The fiber functor criterion of Bichon, De Rijdt and Vaes \cite{bdv} gives the dual cocycle. Finally if $K=K_{tor}$, Theorem~\ref{qcross} with trivial action gives $(K\times\widehat D)_{tor}=K\times\widehat D$.
\end{proof}

For example, let the binary tetrahedral group act on $SU_2$ through its defining embedding. Its action on the axes has tetrahedral image and the base of $G_{tor}$ is just $\{I,-I\}$. Theorem~\ref{lift} restores the entire group up to twist. For a projective action, the unitary implementers can have a nontrivial multiplier. We examine this case next.

Let $D$ be a finitely generated discrete group. For a homomorphism $\rho:D\to PU_n$, choose unitary lifts $R_d$ with $R_1=I$. We have
\[
 R_dR_e=c_\rho(d,e)R_{de},\qquad c_\rho(d,e)\in\mathbb T.
\]
Associativity gives the $2$-cocycle identity, and changing the phases of the $R_d$ changes $c_\rho$ by a coboundary. Here $H^2(D,\mathbb T)$ is ordinary group cohomology with trivial action. Its elements describe multipliers of projective representations. The unitary dual cocycles used to twist quantum groups are on a different object.

Write $G_\rho$ for the crossed product with free unitary base, given by
\[
 C(G_\rho)=C(U_n^+)\rtimes D,\qquad s_du s_d^*=R_d^*uR_d.
\]
We first follow the multiplier through an arbitrary unitary fiber functor. The argument will also apply with a classical base.

\begin{lem}\label{multiplier}
Suppose $G$ has group-like unitaries $s_d$ forming a copy of $D$ and an $n$-dimensional unitary representation $u$ satisfying $s_du s_d^*=R_d^*uR_d$. Under any unitary dual $2$-cocycle twist, their images $t_d,v$ satisfy
\[
 t_dv t_d^*=S_d^*vS_d,\qquad S_d S_e=c_\rho(d,e)S_{de},
\]
for unitary matrices $S_d$ on the $n$-dimensional space of $v$.
\end{lem}
\begin{proof}
Denote the representation $s_d$ on a line by $L_d$. We have unitary intertwiners
\[
 C_d:L_d\otimes u\to u\otimes L_d,\qquad
 m_{d,e}:L_d\otimes L_e\to L_{de},
\]
given in the original Hilbert spaces by $R_d$ and $1$. As maps from $L_d\otimes L_e\otimes u$ to $u\otimes L_{de}$ they satisfy
\[
 (1\otimes m_{d,e})(C_d\otimes1)(1\otimes C_e)
    =c_\rho(d,e)C_{de}(m_{d,e}\otimes1).
\]
Apply the dimension-preserving unitary monoidal equivalence of the twist. Identify tensor products by its structural unitaries and choose a unit vector on each image line. The image of $m_{d,e}$ is now a scalar of modulus one. It occurs once on each side and cancels. The image $S_d$ of $C_d$ therefore satisfies the same multiplier identity. Its intertwiner equation gives the first formula, and the multiplication of the one-dimensional coefficients gives $t_dt_e=t_{de}$.
\end{proof}

For the free unitary base this necessary condition determines all the possible twisted quantum groups. Different projective representations in the following description can give isomorphic crossed products.

\begin{thm}\label{alltwists}
For $n\geq2$ the isomorphism types of the unitary dual $2$-cocycle twists of $G_\rho$ are precisely the groups $G_\sigma$ obtained from homomorphisms $\sigma:D\to PU_n$ with
\[
 [c_\sigma]=[c_\rho]\quad\text{in }H^2(D,\mathbb T).
\]
The description keeps the degree group $D$ and the defining $n$-dimensional representation.
\end{thm}
\begin{proof}
Start with a twist and the matrices of Lemma~\ref{multiplier}. Their projective classes give $\sigma$. We identify the coefficient algebra generated by $v$ in this twist. The original crossed product is of Kac type, and the twist preserves intrinsic and Hilbert space dimensions. The two dimensions therefore still agree on every irreducible, so the twisted group is of Kac type. In particular $v$ and $\bar v$ are unitary. By universality we have a surjection from $\mathcal R_{U_n^+}$ onto the algebra $B$ generated by their coefficients.

This surjection identifies the two defining matrices and gives inclusions of their concrete intertwiner spaces for all colored tensor powers. The dimensions on the $B$ side are those of the corresponding powers of $u$ in the original category by the unitary monoidal equivalence, which carries conjugates to conjugates. These were exactly the dimensions for $U_n^+$, since its polynomial algebra embeds in $\mathcal R_{G_\rho}$. All the inclusions of intertwiner spaces are equalities. Woronowicz duality \cite{wtk} now identifies $B$ with $\mathcal R_{U_n^+}$. This also follows from the unitary fiber functor classification of Bichon, De Rijdt and Vaes \cite{bdv}.

The polynomial algebra of the twist is the direct sum of the spaces $B t_d$. Indeed the original simple objects are the pairs $(V,d)=(V,1)\otimes L_d$, with $V$ irreducible in the base. Their images still form the complete list of simples. Their coefficient coalgebras in different degrees are linearly independent. Multiplication by $t_d$ is invertible, so the relation in Lemma~\ref{multiplier} gives exactly the crossed product $B\rtimes D$. Taking universal completions gives $G_\sigma$.

Conversely choose lifts $R_d,S_d$ for $\rho,\sigma$ having the same multiplier, which is possible by the equality of cohomology classes. The two crossed products have the same graded objects and morphisms as in the proof of Theorem~\ref{lift}. Take the identity functor on this linear category from $G_\rho$ to $G_\sigma$. For the tensor constraint on $(V,d),(W,e)$ use
\[
 J_{(V,d),(W,e)}=1\otimes W(h_d),\qquad h_d=R_d^{-1}S_d\in U_n.
\]
Evaluation at $h_d$ intertwines the action on $W$ conjugated by $S_d$ with the one conjugated by $R_d$. For a triple of degrees $d,e,f$, the matrix on the third representation in the two composites is evaluation at $h_{de}$ and at $R_e^{-1}h_dR_e h_e$, respectively. These agree because
\[
 R_e^{-1}h_dR_e h_e=(R_dR_e)^{-1}S_dS_e=R_{de}^{-1}S_{de}.
\]
The middle representation gets the same $W(h_d)$ in both composites, and $h_1=I$. This gives a dimension-preserving unitary monoidal equivalence, hence a unitary dual $2$-cocycle twist by \cite{bdv}.
\end{proof}

At $n=2$ we can decide which multipliers allow toral generation. We use $\mathbb Z_2$ additively and identify its elements with $0,1$ in the exponent of $-1$.

\begin{thm}\label{cup}
For $\rho:D\to PU_2$, a unitary dual $2$-cocycle twist of $G_\rho$ is generated by its tori if and only if there are homomorphisms $a,b:D\to\mathbb Z_2$ with
\[
 [c_\rho]=\big[(d,e)\to(-1)^{b(d)a(e)}\big]
\]
in $H^2(D,\mathbb T)$. Equivalently, the multiplier is represented by a projective action with image in a Klein four rotation group.
\end{thm}
\begin{proof}
By Theorem~\ref{alltwists} and Corollary~\ref{freeaxes}, we need a projective action with the given multiplier preserving at least $2$ distinct unoriented axes in $\mathbb R^3$. A group of rotations preserving two distinct lines acts on both by signs. If the lines are orthogonal, these lines and their common perpendicular give an orthogonal basis in which all the rotations are diagonal signs of determinant one. If the lines are not orthogonal, their signs agree by invariance of their scalar product. The action on their plane is scalar and the perpendicular is fixed, giving a subgroup of the same kind. Conversely any subgroup of such a Klein four group preserves all three coordinate axes.

Up to conjugation in $PU_2$, the Klein four group has unitary representatives $I,X,Z,XZ$, where
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
A homomorphism to this group has lifts $X^{a(d)}Z^{b(d)}$ for two sign characters $a,b$. Since $ZX=-XZ$, their multiplier is precisely $(-1)^{b(d)a(e)}$. This proves both implications.
\end{proof}

The zero class recovers the lifting result. A nonzero class can also work even when the original projective action has no invariant axis. For example take $D=\mathbb Z^2*\mathbb Z$ with commuting generators $p,q$ and free generator $t$. Send $p,q$ to the projective classes of $X,Z$. First send $t$ to a rotation cycling the three Klein axes, and then send it to the identity. Both projective representations have the same nonzero multiplier class. Indeed both lift to the central extension presented by adjoining a central involution $z$ with $pq=zqp$ in place of $pq=qp$, sending $z$ to $-I$. The kernel of this extension is $\langle z\rangle$ by its presentation, and a section therefore gives the same multiplier for both representations. Its restriction to $p,q$ has commutator $-1$. The first action has no invariant axis and the second has three. Thus a twist really changes the answer here.

We now impose a relation on the element cycling the axes. Take
\[
 D=\mathbb Z^3\rtimes\mathbb Z,\qquad t e_i t^{-1}=e_{i+1}
\]
with subscripts taken modulo $3$. Let $e_1,e_2,e_3$ act by the three distinct half-turns in the diagonal Klein four group of $SO_3$, and let $t$ act by the rotation cycling the coordinate axes. This defines the tetrahedral homomorphism $\rho:D\to A_4\subset PU_2$ of \cite{008}. For any two different $e_i,e_j$, the commutator of their unitary lifts is $-I$. This follows from the representatives $X,Z,XZ$ in the preceding proof.

For this $D$, every homomorphism $D\to\mathbb Z_2$ has the same value at $e_1,e_2,e_3$, since they are conjugate. Consequently a multiplier from Theorem~\ref{cup} has commutator $+1$ on $e_1,e_2$, whereas $c_\rho$ has commutator $-1$. The ratio $c(d,e)/c(e,d)$ for commuting $d,e$ is unchanged by a coboundary. This already rules out a torally generated twist of the example with free unitary base. We compute the subgroup for every twist, including the case of a classical base.

\begin{samepage}
\begin{thm}\label{tetraall}
Let $K=SU_2$ or $U_2^+$, let $D$ act on the defining matrix of $K$ by the tetrahedral homomorphism above, and put $C(G)=C(K)\rtimes D$. Both groups are connected compact matrix quantum groups. For every unitary dual $2$-cocycle twist $G'$ one has
\[
 (G')_{tor}\simeq
 \begin{cases}
 \widehat{\mathbb Z_2\times D},&K=SU_2,\\
 \widehat{\mathbb Z\times D},&K=U_2^+.
 \end{cases}
\]
In both cases this is a proper subgroup. For $K=SU_2$ the discrete dual of $G$ has polynomial growth of degree $7$.
\end{thm}
\end{samepage}
\begin{proof}
Let $v,t_d$ be the transported defining matrix and degree lines of Lemma~\ref{multiplier}. Write $S_i=S_{e_i}$. Preservation of the multiplier gives $S_i S_j=-S_j S_i$ for distinct $i,j$. Each $S_i$ is traceless by conjugating by some $S_j$, so its square is scalar by Cayley--Hamilton. Their projective classes are distinct commuting half-turns in $SO_3$. Their axes are pairwise perpendicular, and the lines invariant under all three are exactly these axes. The projective class of $S_t$ permutes the three axes cyclically, since conjugation by $t$ cycles the $e_i$. There is therefore no line invariant under the whole projective action arising from the twist.

In a group-dual quotient, a two-dimensional $v$ with distinct weights has the form $P g+(I-P)h$ with $P$ of dimension one. Conjugation by the image of $t_d$ conjugates the weights. The matrix equality with $S_d^*vS_d$ and linear independence of group elements show that $S_d$ preserves or interchanges the two lines. Their unordered pair represents an invariant unoriented axis in $\mathbb R^3$, which we have just excluded. Thus $v=zI_2$ on every torus. The coefficient $z$ is group-like and commutes with every $t_d$ by covariance. In the $SU_2$ case $1$ is a constituent of $v\otimes v$, which gives $z^2=1$. The scalar relation defines a quantum subgroup, since the coproduct, counit and antipode preserve the relations $v_{12}=v_{21}=v_{11}-v_{22}=0$. It is proper because $v$ is still irreducible of dimension $2$. Its algebra is generated by group-like elements since $v$ and the $t_d$ generate the whole category. It is therefore itself a torus, containing every torus of $G'$.

To check that its discrete group has exactly the displayed presentation, first consider the untwisted group. The scalar specialization gives $\mathbb Z_2\times D$ or $\mathbb Z\times D$ by the universal relations, the scalar $z$ being independent of $D$. It defines a grading of the representation category by this group. In fact the base defining matrix is homogeneous of degree $z$, its conjugate has degree $z^{-1}$, and the lines have degrees $d$. Every tensor word in these objects is homogeneous, and every simple constituent has the same degree as that word. This degree is intrinsic to the simple, by its actual scalar restriction. The grading passes through the monoidal equivalence. In the twist it gives a Hopf $*$-map sending the coefficient matrix of a homogeneous simple of degree $g$ to $gI$. Multiplication is respected because constituent degrees multiply, and conjugation inverts degrees. The map is onto the group algebra with the original degrees. This gives the reverse bound on the scalar presentation.

For connectedness we use the convention of \cite{008} that there is no nontrivial finite quantum quotient. The group $D$ is torsion-free, so a simple of degree $d\ne1$ has tensor powers of infinitely many degrees. In identity degree, each nontrivial simple of $SU_2$ generates infinitely many simples by the usual tensor rules. For $U_2^+$ the $m$-th tensor power of a nonempty word $w$ contains $w^m$, as recalled in \cite{008}. The same argument applies after twisting. In both cases $u\oplus s_{e_1}\oplus s_t$ gives an embedding of $G$ in $U_4^+$.

Finally take $K=SU_2$. Inner automorphisms preserve the isomorphism class of each base representation. The fusion rules are therefore the product rules on pairs $(j,d)$ with $j\geq0$ and dimension $j+1$. With the defining representation and the lines of a symmetric generating set of $D$, the length of $(j,d)$ is $j+|d|$. Each letter contributes to at most one of the two lengths, and the corresponding minimum is attained by concatenation. The subgroup $\mathbb Z^3\times\langle t^3\rangle$ has index $3$, so balls in $D$ have size comparable to $r^4$. Since $\sum_{j\leq r}(j+1)^2$ is comparable to $r^3$, the product ball has volume comparable to $r^7$, by using radii $r/2$ and $r$ in both factors as lower and upper bounds.
\end{proof}

For the free unitary base there is an additional rigidity statement. Here we can recover the entire quantum group from the projective action obtained in the proof.

\begin{cor}
Every unitary dual $2$-cocycle twist of the tetrahedral crossed product with base $U_2^+$ is isomorphic to that crossed product.
\end{cor}
\begin{proof}
By Theorem~\ref{alltwists} such a twist is $G_\sigma$ for a projective action with the same multiplier class. After conjugating in $SO_3$, the labeled half-turns $\sigma(e_i)$ coincide with $\rho(e_i)$, since their labeled triples of perpendicular axes can be matched by an orientation-preserving orthogonal matrix. Both $\sigma(t)$ and $\rho(t)$ induce the same $3$-cycle on these axes. Their quotient is a diagonal rotation in the Klein group $V$. If $r=\rho(t)$, the four elements of $Vr$ are all conjugate to $r$ by $V$, since the centralizer of $r$ in $V$ is trivial since $r$ cycles its three nonidentity elements. This conjugation fixes the labeled half-turns as well. We have matched all generators of $D$, so the actions are unitarily conjugate projectively. The corresponding change of basis on $u$ gives the crossed product isomorphism.
\end{proof}

\section{Liberation by enlarging the diagonal torus}

Write $T_N$ for the group of diagonal signs and $\mathbb T^N$ for the full diagonal subgroup of $U_N$. We first enlarge the signs by imposing half-commutation on free involutions. The resulting group dual can be read directly in the model $[E]$ of \cite{bdvhalf}. For this construction we always take the polynomial Hopf $*$-subalgebra generated by $z_{ij}s$ and its universal completion.

\begin{lem}
In the defining representations one has $[\mathbb T^N]=T_N^*$. For a compact $K\subset O_N$ with $-I\in K$ one has $[K]=K$.
\end{lem}
\begin{proof}
On $\mathbb T^N$ the diagonal generators $x_i=z_i s$ are involutions and $x_ix_jx_k=z_i\bar z_j z_k s=x_kx_jx_i$. Conversely in the abstract group with these relations put $a_i=x_ix_N$ for $i<N$. The relations $x_ix_Nx_j=x_jx_Nx_i$ make the $a_i$ commute, and $x_N$ inverts them. Every element thus has the form $\prod_{i<N}a_i^{m_i}x_N^\epsilon$ with $\epsilon=0,1$. In the model the $a_i=z_i\bar z_N$ are independent characters and the last factor has degree $\epsilon$ in the crossed product. The normal forms are distinct. In particular the discrete group is $\mathbb Z^{N-1}\rtimes\mathbb Z_2$, with the inversion action. For real $K$ the conjugation action is trivial. On $K\times\{1,-1\}$ the matrix of the model takes the values $\pm k$, whose range is $K$.
\end{proof}

In taking joins, the full matrix model keeps both degrees of the crossed product. This makes it possible to recover the affine quantum group from an ordinary generation statement on $E$.

\begin{lem}\label{modeljoin}
If conjugation-stable compact subgroups $E_i\subset U_N$ generate $E$, then the subgroups $[E_i]$ generate $[E]$.
\end{lem}
\begin{proof}
Restriction gives the subgroup maps. Write an element in a Hopf $*$-ideal killed by them as $x=f_0+f_1s$ in $\mathcal R_E\rtimes\mathbb Z_2$. For any list $i_1,\ldots,i_m$, apply the restrictions on the legs of its iterated coproduct, then include each target in its crossed product. The result is zero. Its components in multidegrees $(0,\ldots,0)$ and $(1,\ldots,1)$ are the restrictions of $f_0(e_1\ldots e_m)$ and $f_1(e_1\ldots e_m)$ respectively. Products from the $E_i$ are dense in $E$. Hence both coefficients vanish.
\end{proof}

For $K=O_N$ the half-liberated group is $O_N^*=[U_N]$, by Bichon and Dubois-Violette \cite{bdvhalf}. For arbitrary $K$ we determine both the half-liberation and its classical group.

\begin{thm}\label{halfform}
For a compact $K\subset O_N$ put $E=\langle K,\mathbb T^N\rangle$. Then
\[
 \langle K,T_N^*\rangle=[E],\qquad [E]_{\rm class}=E\cap O_N.
\]
In particular this construction preserves the original classical group exactly when $K=E\cap O_N$.
\end{thm}
\begin{proof}
We can adjoin $-I$ to $K$ on the left since it belongs to $T_N^*$. It also belongs to $\mathbb T^N$. The preceding lemmas applied to this enlarged real group and to $\mathbb T^N$ give the first equality.

Let a character of $\mathcal R_{[E]}$ give the real matrix $a$. The even coefficients $(z_{ij}s)(z_{kl}s)=z_{ij}\bar z_{kl}$ generate the algebra of representative functions of the projective image of $E$. Indeed they are the coefficients of the faithful defining representation of that image on $\mathbb C^N\otimes\overline{\mathbb C^N}$. The restriction of the character is therefore evaluation at the class of some $e\in E$. It follows that
\[
 a_{ij}a_{kl}=e_{ij}\bar e_{kl}\qquad\text{for all }i,j,k,l.
\]
The two vectors of matrix entries have the same outer product, hence $a=\lambda e$ for a scalar $|\lambda|=1$. The scalar circle lies in $E$, so $a\in E\cap O_N$. Conversely each real $a\in E$ is fixed by conjugation. Evaluation at $a$ and $s=1$ gives a character with the required matrix.
\end{proof}

The classical group $E$ has a particularly simple form. The following description also tells us how to find it from the matrices of $K$. It applies with complex entries.

\begin{prop}\label{blocks}
For a compact $K\subset U_N$, join $i,j$ whenever some column of some $k\in K$ has nonzero entries in both rows $i,j$. Let $B$ range over the connected components of this graph, including isolated vertices. We have
\[
 E=\langle K,\mathbb T^N\rangle
   =\big(\prod_B U_{|B|}\big)\rtimes P,
\]
where $P$ is the permutation group induced by $K$ on these blocks. The unitary factors act on their coordinate subspaces.
\end{prop}
\begin{proof}
Let $\mathcal A$ be the unital matrix $*$-algebra generated by $k d k^*$ for $k\in K$ and diagonal matrices $d$. It contains the diagonal algebra. Multiplying $k e_{rr} k^*$ on the left and right by $e_{ii},e_{jj}$ gives $k_{ir}\bar k_{jr}e_{ij}$. Along paths we obtain all matrix units of each block, and all the generators are block diagonal. Thus $\mathcal A=\bigoplus_B M_{|B|}(\mathbb C)$. The group $K$ normalizes $\mathcal A$, hence permutes its minimal central projections.

The complexified Lie algebra of $E$ contains the diagonal matrices and each $k e_{rr} k^*$. It is invariant under conjugation by $\mathbb T^N$. For $i\ne j$ the weight $z_i\bar z_j$ has the one-dimensional space $\mathbb C e_{ij}$. Projecting to this weight shows that the Lie algebra contains both matrix units of every edge. Brackets along paths give the full matrix Lie algebra on each block. On the other hand $E$ permutes the blocks, so its identity component preserves them individually. We obtain $E^0=\prod_B U_{|B|}$. Every block permutation in $P$ has an order-preserving coordinate representative between the corresponding ordered blocks. Its difference from any given lift lies in the product of the unitary groups. These representatives form a subgroup of $E$, proving the splitting.
\end{proof}

For real $K$, the classical part in Theorem~\ref{halfform} is consequently $(\prod_B O_{|B|})\rtimes P$. For instance the symmetry group of a regular hexagon in the plane contains the diagonal signs when one reflection is taken about the first coordinate axis. Its rotation through $\pi/3$ joins the two coordinates. Thus $E=U_2$, and the half-liberation already has classical part $O_2$.

We use the same blocks for the free diagonal construction. To describe the semidirect product in Theorem C, let $X=\mathop{\widehat *}_B X_B$ be the dual free product of the block quantum groups. By Wang's free product construction \cite{wangfree}, its polynomial algebra is the free product of the $\mathcal R_{X_B}$, and its matrix $V$ is block diagonal. The finite group $P$ acts on $X$ by the coordinate identifications of equal blocks. The semidirect product $X\rtimes P$ has underlying algebra $\mathcal R_X\otimes C(P)$ and matrix $V P_p$ on the component $p\in P$, with $P_p$ the corresponding permutation matrix. Its multiplication as a quantum group uses the action of $P$. This differs from the crossed product of coordinate algebras in Theorem~\ref{cross}.

For clarity, these matrices generate the indicated algebra. For a row $i$ in block $A$, the sum of $u_{ij}u_{ij}^*$ over $j\in B$ is the indicator of $pB=A$. These functions separate the elements of $P$, and one can now multiply the matrix by the inverse block permutation to recover $V$. The subgroup $X$ is restriction to $p=1$, and $P$ comes from the counit on $X$. They generate $X\rtimes P$ since restricting the coproduct first to $X$ and then to $P$ gives the identification with $\mathcal R_X\otimes C(P)$.

The cases $K=O_N$ and $K=U_N$ are the generation theorems of Chirvasitu \cite{chir}. For an arbitrary $K$, the coordinate blocks determine the answer.

\begin{thm}\label{fullform}
With the blocks and the group $P$ of Proposition~\ref{blocks}, for compact real and complex matrix groups respectively we have
\[
 \langle K,T_N^+\rangle
    =\big(\mathop{\widehat *}_B O_{|B|}^+\big)\rtimes P,
 \qquad
 \langle K,\mathbb T_N^+\rangle
    =\big(\mathop{\widehat *}_B U_{|B|}^+\big)\rtimes P.
\]
The classical parts are respectively $E\cap O_N$ and $E$.
\end{thm}
\begin{proof}
Write $Y$ for the left side in either case. The indicated semidirect product contains the free diagonal torus in its block diagonal subgroup. Its classical part is $(\prod_B O_{|B|})\rtimes P$ or $(\prod_B U_{|B|})\rtimes P$, since a character of a free product is specified independently on its factors. Thus it contains $K$, proving the upper bound. In the complex case $Y$ contains $K$ and $\mathbb T^N$, hence all of $E$. In the real case $Y$ contains $\langle K,T_N^*\rangle$ and therefore $E\cap O_N$ by Theorem~\ref{halfform}. In particular the block permutation group and the full product of classical block groups lie in $Y$.

In a single block of size $m$, the conjugates of the free diagonal torus by the classical group generate $O_m^+$ or $U_m^+$. Indeed, these conjugates already generate a subgroup containing the classical group. In the real case this follows by reflections, in the complex case by diagonalization. Chirvasitu's generation theorems \cite{chir} now apply, with the size-one case immediate. Thus the restrictions to these conjugates form a jointly inner faithful family of Hopf algebra maps on each block.

By Chirvasitu's free product theorem \cite{enough}, the free products of these restrictions, with one choice made independently per block, form a jointly inner faithful family on $\mathcal R_X$. The corresponding subgroups of $X$ are exactly the conjugates of the single free diagonal torus by the block diagonal classical matrices. Indeed its discrete group is the free product of the corresponding diagonal groups from the blocks. All the conjugating matrices lie in $Y$, hence every one of these subgroups lies in $Y$. We get $X\subset Y$ and $P\subset Y$. These two subgroups generate the semidirect product, as observed above.
\end{proof}

For a connected coordinate graph, adjoining the free diagonal torus gives $O_N^+$ or $U_N^+$ irrespective of the size of the original classical group. At the opposite extreme stand the signed permutation matrices $H_N=T_N\rtimes S_N$. Here all blocks are singletons and we recover the quantum group $H_N^{[\infty]}$ of Raum and Weber \cite{rw}.

\begin{cor}\label{signs}
For $H_N$ the ordinary diagonal construction gives
\[
 \langle H_N,T_N^+\rangle
   =H_N^{[\infty]}=\widehat{\mathbb Z_2^{*N}}\rtimes S_N\ \subset H_N^+.
\]
The inclusion is proper for every $N\geq3$, although both sides have classical part $H_N$ and the same diagonal torus.
\end{cor}
\begin{proof}
The formula follows from Theorem~\ref{fullform}. On the component $p$ its matrix entries are $g_i(P_p)_{ij}$ for free involutions $g_i$. Thus every square $u_{ij}^2$ belongs to the central copy of $C(S_N)$. The matrix is orthogonal and cubic, meaning that different entries of one row or column have product zero. These are the defining relations for $H_N^+$, and diagonalizing its defining matrix in the original basis leaves precisely the free involutions.

For properness take free involutions $a,b$ and put $p=(1+a)/2$. The orthogonal cubic matrix
\[
 \begin{pmatrix}p&1-p&0\\1-p&p&0\\0&0&b\end{pmatrix}
\]
extends by the identity for $N>3$. Its first squared entry $p$ does not commute with $b$, since the reduced words $ab$ and $ba$ differ. It therefore violates the centrality just proved. Its coefficients give a group-dual quotient since $p,1-p$ form the usual quantum permutation of a pair and $b$ is group-like. The commutative cubic relations give exactly the signed permutation matrices.
\end{proof}

\section{From diagonal tori to Fourier tori}\label{fourier}

A matrix of projections with each row and column summing to one is called magic. The universal $N\times N$ magic matrix defines the quantum permutation group $S_N^+$ of Wang \cite{wangfinite}. In this matrix its standard diagonal torus is trivial. On a diagonal magic matrix all diagonal entries are one. There is more to see after a Fourier change of basis, and the choice of a Fourier matrix matters even for finite abelian groups.

\begin{prop}
Partition the $N$ coordinates into blocks identified with the underlying sets of finite abelian groups $A_1,\ldots,A_r$. Let $Q$ be the direct sum of their normalized character tables, in the convention that $Q$ diagonalizes translations. Then
\[
 T_Q(S_N^+)=\widehat{\widehat A_1*\ldots*\widehat A_r},
 \qquad T_Q(S_N)= A_1\times\ldots\times A_r
\]
with the classical groups acting by independent translations. Up to permutation of the coordinates, every group-dual subgroup of $S_N^+$ is contained in a torus of this form.
\end{prop}
\begin{proof}
A coaction of a group dual on $\mathbb C^N$ is a grading by the discrete group. Diagonality in a Fourier basis makes the characters on a block homogeneous. Its trivial character is the block unit, a homogeneous idempotent and hence of degree one. Multiplication and involution of the characters give exactly the group relations of $\widehat A_j$ in that block. Different blocks have zero products and give no further relations, since the free product of the gradings defines a coaction preserving the counting trace. This gives the first equality. Abelianizing gives the independent translations in the second.

Conversely, in any grading the minimal projections of the neutral subalgebra split the set into blocks. In a block with unit $p$ its neutral part is $\mathbb Cp$. Each nonzero homogeneous vector $x$ has $x^*x$ a positive multiple of $p$, so is invertible in this block and is a scalar multiple of a unitary. Each degree space has dimension one, since $x^*y$ is scalar for $y$ of the same degree. The support is consequently a finite abelian subgroup $F$ of the grading group. To identify the grading explicitly, normalize each homogeneous unitary to take value one at a fixed point of the block. The normalized elements multiply according to $F$. Evaluation of these elements identifies the block with $\widehat F$, since they separate its points and its cardinality is $|F|$. The gradings on all blocks therefore factor through the indicated free product quotient on discrete groups. This proves cofinality in the embedded sense, in agreement with the grading approach of Bichon \cite{bichon}.
\end{proof}

Keeping the block actions is important. The regular Klein four subgroup on $4$ points is transitive. A block torus containing it must have just one block. A cyclic block of size $4$ cannot contain that subgroup, whereas the character table of $\mathbb Z_2^2$ gives it directly. For generation we recall the formula using just two disjoint pairs.

\begin{thm}\label{perm}
For $N\geq4$ put $Q=F_2\oplus F_2\oplus I_{N-4}$. The torus $T_Q(S_N^+)$ has discrete group $\mathbb Z_2*\mathbb Z_2$, and
\[
 S_N^+=\langle S_N,T_Q(S_N^+)\rangle.
\]
The permutation conjugates of this one torus already generate $S_N^+$.
\end{thm}
\begin{proof}
The block computation gives the discrete group, with the two factors acting on disjoint pairs. For $N=4$ the maximality of $S_4\subset S_4^+$ follows from the classification in \cite{four}. The torus is nonclassical, so the join is $S_4^+$. For $N=5$ use the maximality in \cite{easy}. The rank step $S_N^+=\langle S_N,S_{N-1}^+\rangle$ of Brannan, Chirvasitu and Freslon \cite{bcf} applies for every $N\geq5$. Our torus fixes the last point when $N>4$, so induction proves the formula. Its classical subgroup contains the transposition on its first pair, and the conjugates of this transposition generate $S_N$. The subgroup generated by the conjugate tori thus contains both factors of the displayed join.
\end{proof}

It follows, for instance, that the construction $\langle K,S_N^+\rangle$ for $S_N\subset K\subset U_N$ is exactly $\langle K,T_Q(S_N^+)\rangle$ for $N\geq4$. This gives a precise Fourier interpretation of the soft liberation operation. Its agreement with any independently prescribed easy liberation still requires identifying the resulting subgroup.

For $H_N^+$, the torus in the proof of Corollary~\ref{signs} has an equally explicit Fourier basis. We compute the full standard torus in that basis. Each copy of $F_2$ below is the matrix $2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.

\begin{prop}\label{mixed}
For $Q=F_2^{\oplus r}\oplus I_{N-2r}$ and $0\leq 2r\leq N$, the discrete group of $T_Q(H_N^+)$ is
\[
 (\mathbb Z_2^2)^{*r}*\mathbb Z_2^{*(N-2r)}.
\]
Factors of multiplicity zero are omitted. In particular a Fourier block on two coordinates already gives tori outside $\langle H_N,T_N^+\rangle$ when $N\geq3$ and $r=1$.
\end{prop}
\begin{proof}
The basis change is real, so the diagonal weights are involutions. In a block with weights $g,h$ the original matrix becomes
\[
 \frac12\begin{pmatrix}g+h&g-h\\g-h&g+h\end{pmatrix}.
\]
The product of its first two entries is $(hg-gh)/4$. Thus the cubic relations are precisely $gh=hg$ in this block. Distinct blocks occupy disjoint rows and columns, and there are no relations between them. Conversely the free product of the displayed groups gives exactly these orthogonal cubic matrices. For the last assertion set $g=1,h=a$ and use a free involution $b$ on a singleton. This gives the witness of Corollary~\ref{signs}.
\end{proof}

One can also see why the one-block calculation is insufficient in degree $4$ and higher. Set $v_{ij}=u_{ij}^2$ in $C(H_N^+)$. These form a magic matrix, and the cubic relations give $\Delta(v_{ij})=\sum_k v_{ik}\otimes v_{kj}$. Commutativity of the entries of $v$ therefore defines a quantum subgroup of $H_N^+$. It contains the diagonal torus, $H_N$, and every permutation conjugate of the tori with $r=1$ in Proposition~\ref{mixed}. Indeed in the only moving pair the squares are $(1\pm gh)/2$, and all the other squared entries are scalars. This subgroup is proper for $N\geq4$ since $S_N^+\subset H_N^+$ has $v=u$. Two Fourier pairs already violate that relation. Their supports contain the two projections $(1+g_1h_1)/2$ and $(1+g_2h_2)/2$ from different free factors.

\begin{question}\label{fourierq}
Let $\mathcal F_N$ consist of the matrices $F_2^{\oplus r}\oplus I_{N-2r}$ for $0\leq 2r\leq N$. Do we have
\[
 H_N^+=\langle H_N,T_Q(H_N^+)\mid Q\in\mathcal F_N\rangle
\]
for every $N$?
\end{question}

This is the Fourier liberation question for $H_N^+$ restricted to a finite family of pair blocks. Its classical input supplies all permutations of the coordinates. Brannan, Chirvasitu and Freslon \cite{bcf} prove $H_N^+=\langle S_N,H_{N-1}^+\rangle$ for $N\geq6$. Adding a fixed point sends each Fourier torus at degree $N-1$ into the one with the same pairs at degree $N$, as is seen by killing the extra singleton generator. Thus an affirmative answer at $N=5$ would settle every $N\geq5$. The lower degrees are separate. At $N=2$ the support matrix has the form $\left(\begin{smallmatrix}p&1-p\\1-p&p\end{smallmatrix}\right)$ and $p$ is central since every entry is supported either on $p$ or on $1-p$. In this case the two components are the diagonal and antidiagonal matrices of independent involutions, so the diagonal torus together with $S_2$ suffices. The first degrees left by these arguments are $3,4,5$.

\section{Fourier liberation for graph symmetries}\label{graphs}

Let $X$ be a finite simple graph, with vertex set $I$ and adjacency matrix $d$. Its quantum automorphism group $G^+(X)$ has as coordinates the entries of the universal magic matrix $u$ satisfying $du=ud$. Its classical subgroup $G(X)$ is the ordinary automorphism group. One partitions the vertices into cyclic blocks and Fourier transforms on each block. We say that $G(X)\subset G^+(X)$ is a cyclic Fourier liberation if adjoining all the resulting tori to $G(X)$ gives $G^+(X)$.

Consider first the star $K_{1,n}$, with $n\geq4$ leaves. Its center is the unique vertex of degree $n$ and is fixed by every quantum automorphism, since $d1$ is fixed. The remaining magic block on the leaves is unrestricted, so the two groups are $S_n$ and $S_n^+$. By Theorem~\ref{perm} we therefore have
\[
 G^+(K_{1,n})=\big\langle G(K_{1,n}),\widehat{\mathbb Z_2*\mathbb Z_2}\big\rangle,
\]
where the displayed torus flips two disjoint pairs of leaves and fixes all other vertices. For a square the starting group is the dihedral group of order $8$. Here one takes the two pairs of opposite vertices.

\begin{prop}\label{squaregraph}
For the square $C_4$, Fourier transformation on the two pairs of opposite vertices gives a torus $T=\widehat{\mathbb Z_2*\mathbb Z_2}$, and $G^+(C_4)=\langle G(C_4),T\rangle$.
\end{prop}
\begin{proof}
Order the vertices by opposite pairs. Each vertex is adjacent to both members of the other pair, so independent flips of the two pairs preserve adjacency, even when their involutions are free. To see that the join gives everything, pass to the complementary graph, a matching. This preserves $G^+$ because the all-ones matrix commutes with every magic matrix. Commutation with the matching makes each $2\times2$ block of $u$ of the form
\[
 \begin{pmatrix}a&b\\b&a\end{pmatrix}.
\]
The four block sums $a+b$ form a $2\times2$ magic matrix, hence are $p,1-p,1-p,p$ in row order. The projection $p$ is central since each entry lies under $p$ or $1-p$. On $p=1$ the magic matrix consists of two independent flip blocks, giving $T$. Translation by the classical permutation exchanging the pairs identifies the other central summand with the first. Restrictions to $T$ and its translate therefore separate the two summands, which proves generation.
\end{proof}

For the general computation choose a partition $I=A_1\sqcup\ldots\sqcup A_r$ and a finite abelian group structure on each part. On $A_j$ take the orthonormal basis $|A_j|^{-1/2}\chi$, with $\chi\in\widehat A_j$, extended by zero to $I$. Let $F$ have these vectors as columns, and write $T(F)=T_{F^*}(G^+(X))$. Thus the Fourier matrices are combined by direct sum. All choices of labels on the vertices are allowed.

\begin{samepage}
\begin{thm}\label{fouriergraph}
Put $M=F^*dF$, and write $g_{j,\chi}$ for the copy of $\chi$ in the $j$-th free factor. The discrete group of $T(F)$ is
\[
 \big(\widehat A_1*\ldots*\widehat A_r\big)\big/
 \big\langle\!\big\langle g_{j,\psi}=g_{i,\chi}\ \big|\ M_{j\psi,i\chi}\ne0\big\rangle\!\big\rangle .
\]
Every group-dual subgroup of $G^+(X)$ is contained in some $T(F)$ of this form.
\end{thm}
\end{samepage}
\begin{proof}
The block computation of Section~\ref{fourier} gives the free product before imposing adjacency. In this basis $u$ is diagonal, so the extra relation in position $(j\psi,i\chi)$ is $M_{j\psi,i\chi}(g_{i,\chi}-g_{j,\psi})=0$, with
\[
 M_{j\psi,i\chi}=\frac{1}{\sqrt{|A_i||A_j|}}
       \sum_{x\in A_j,\,y\in A_i}\overline{\psi(x)}\,d_{xy}\,\chi(y).
\]
This gives precisely the displayed quotient. For the last assertion choose a block Fourier basis for the given group dual in $S_{|I|}^+$, as in Section~\ref{fourier}, and intersect the corresponding torus with $G^+(X)$.
\end{proof}

In particular the test uses every nonzero Fourier coefficient of $d$. The magic relations have already been imposed in the free product. In a Tannakian presentation one must likewise include the multiplication and unit of $\mathbb C^I$, together with $d$ and the adjoints.

Schmidt \cite{schmidt} showed that two nontrivial automorphisms with disjoint supports imply quantum symmetry. For involutions the pair Fourier tori give the following refinement. Write $s_i=(e_a+e_b)/\sqrt2$ and $t_i=(e_a-e_b)/\sqrt2$ for the sum and difference on pair $i=\{a,b\}$. The vectors $s_i$ and the singleton vectors have degree one. Form a graph on the pairs by joining distinct $i,j$ when $\langle dt_j,t_i\rangle\ne0$. Mark $i$ if $\langle ds,t_i\rangle\ne0$ for one of the vectors $s$ of degree one just listed.

\begin{cor}\label{paircomponents}
If $c$ connected components of this graph contain no marked pair, the discrete group of the pair Fourier torus is $\mathbb Z_2^{*c}$. Some pair Fourier torus of $X$ is nonclassical precisely when $X$ admits two nonidentity involutive automorphisms with disjoint supports.
\end{cor}
\begin{proof}
The adjacency matrix is self-adjoint. The relations of Theorem~\ref{fouriergraph} therefore identify the involutions along edges and kill those in marked components. Each surviving component gives a classical automorphism flipping exactly its pairs, by sending its generator to $-1$ and the others to $1$. Conversely, use the transpositions of two disjoint involutions as the pairs. The two classical automorphisms give characters of this same torus. A pair moved by the first has sign values $(-1,1)$, and a pair moved by the second has values $(1,-1)$. Their generators both survive and belong to different components.
\end{proof}

For which graphs does this Fourier transform on pairs already diagonalize the whole quantum group? There is a test one can perform on the ordinary graph. Start with all vertices of one color. At each step split each color class according to the numbers of neighbors in each of the current classes. Stop when no class splits. The final coloring is called the stable coloring. Its classes are unions of quantum orbits, as also follows from the coherent algebra of Lupini, Man\v cinska and Roberson \cite{lmr}.

\begin{samepage}
\begin{prop}\label{stablepairs}
Suppose every stable color class of a finite simple graph $X$ has at most $2$ vertices. Form a graph on the two-point classes by joining two classes when the edges between them are a perfect matching. If this graph has $r$ connected components, then
\[
 G(X)\simeq\mathbb Z_2^r,\qquad
 G^+(X)\simeq\widehat{\mathbb Z_2^{*r}}.
\]
The full quantum group is the single Fourier torus obtained by applying $F_2$ on each two-point class and fixing the singletons.
\end{prop}
\end{samepage}
\begin{proof}
Every color class is preserved by $G^+(X)$ at each step. Indeed, if the indicator $1_C$ is fixed then so is $d1_C$, whose value at a vertex is its number of neighbors in $C$. Its level sets have fixed indicators, by polynomial interpolation in the algebra of vertex functions. Products of these indicators implement the refinement. Starting with the constant function gives the claim.

The fundamental magic matrix is therefore block diagonal on the stable classes. Each singleton is fixed and each pair has a flip matrix with Fourier weights $1,g_i$, where $g_i$ is an involution. A singleton is joined to both members of a given pair or to neither. Between two distinct pairs the adjacency block has constant row and column sums, so it is zero, all ones, or a permutation matrix. Only a permutation matrix acts nontrivially on the difference lines, and it identifies the two involutions. Edges within a pair commute with its flip. Thus there is one free involution per connected component, with no further relations, and abelianization gives the classical group.
\end{proof}

For a tree, the test has a simple description in terms of its ordinary automorphisms. Fulton \cite{fulton} studied trees with automorphism group $\mathbb Z_2^r$ and proved that they have quantum symmetry for $r\geq2$. The full recursive computation for trees is due to van Dobben de Bruyn, Kar, Roberson, Schmidt and Zeman \cite{trees}. Freslon, Meunier and Pournajafi \cite{fmp} characterize quantum symmetry by disjoint supports for all connected block graphs, including trees. In the abelian case for trees we can identify the Fourier torus directly.

\begin{samepage}
\begin{thm}\label{abeliantrees}
Let $X$ be a finite tree. Its quantum automorphism group is a group dual if and only if $G(X)$ is abelian. In this case, for some $r\geq0$, we have
\[
 G(X)\simeq\mathbb Z_2^r,\qquad
 G^+(X)\simeq\widehat{\mathbb Z_2^{*r}},
\]
and a single cyclic-block Fourier torus gives $G^+(X)$, using $F_2$ on the two-point vertex orbits of $G(X)$.
\end{thm}
\end{samepage}
\begin{proof}
On a tree the stable color classes are exactly the classical vertex orbits. To see this, take two vertices of the same stable color and root a copy of the tree at each. Match their neighbors by color. Whenever two vertices have been matched, their numbers of neighbors of each color agree. Removing the already matched parents leaves the same numbers of children of each color. Match these children and continue outwards. Since there are no cycles this constructs an automorphism carrying one initial vertex to the other. The reverse inclusion holds since the coloring is invariant.

Suppose now that $G(X)$ is abelian. Root the tree at its center, inserting a midpoint if the center is an edge. This preserves the classical action on the original vertices. At any vertex of a rooted tree, $m$ isomorphic branches with rooted automorphism group $H$ contribute the factor $H^m\rtimes S_m$ to the automorphism group of the subtree. Indeed one can act independently inside the branches and permute the copies. In an abelian rooted automorphism group a repeated branch must occur exactly twice and must itself be rigid, since exchanging two copies conjugates the first copy of $H$ to the second. Its vertices thus occur in two-point orbits. An unrepeated branch is invariant and its rooted automorphism group is again abelian, so induction gives orbits of size at most $2$ throughout the tree. Proposition~\ref{stablepairs} now applies to the original graph. Conversely the classical points of any group dual $\widehat\Gamma$ are the characters $\Gamma\to\mathbb T$, an abelian group.
\end{proof}

For example, attach two paths of length $1$ and two paths of length $2$ to a common vertex, as pictured below. There are two independent classical flips. The flip of the longer branches exchanges their middle vertices and their tips together. The Fourier transform gives the same involution on both of these pairs, and a second involution on the two short branches.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.75cm]
\draw (0,0)--(-.70,.57) (0,0)--(.70,.57)
      (0,0)--(-.77,-.55)--(-1.54,-1.10)
      (0,0)--(.77,-.55)--(1.54,-1.10);
\foreach \p in {(0,0),(-.70,.57),(.70,.57),(-.77,-.55),(.77,-.55),(-1.54,-1.10),(1.54,-1.10)}
 {\fill[teal!80!black] \p circle (2.1pt);}
\end{tikzpicture}
\end{center}
Thus the classical group is the Klein four group, and the quantum group is the dual of the infinite dihedral group $\mathbb Z_2*\mathbb Z_2$. Taking two branches of each of $r$ distinct positive lengths gives the same construction with $r$ free involutions for every $r\geq2$.

A tree can have two isomorphic branches, each of which admits symmetries of its own. Exchanging the branches then gives an automorphism which need not commute with the flips inside them. We first explain how to combine the corresponding Fourier tori. We write $L_1\mathbin{\widehat *}L_2$ for the compact quantum group whose coordinate algebra is the unital free product $C(L_1)*C(L_2)$, acting on the disjoint union of the two vertex sets.

\begin{samepage}
\begin{prop}\label{combinefourier}
Suppose $L_i\subset S_{n_i}^+$ is generated by a family of group-dual subgroups $D_{i,a}$. Then $L_1\mathbin{\widehat *}L_2$ is generated by the subgroups
\[
 D_{1,a}\mathbin{\widehat *}D_{2,b},
\]
with $a,b$ chosen independently. Furthermore, in the action on two copies of the same vertex set, $L\wr_* S_2$ is generated by $L\mathbin{\widehat *}L$ and the ordinary permutation exchanging the copies.
\end{prop}
\end{samepage}
\begin{proof}
Generation means that the restriction maps on the Hopf $*$-algebras of representative functions are jointly inner faithful. Chirvasitu's free product theorem \cite{enough} gives precisely this property for the free products of the restriction maps. If the discrete groups of the two subgroups are $\Gamma$ and $\Lambda$, the new subgroup is $\widehat{\Gamma*\Lambda}$. Its action is diagonal in the direct sum of the two diagonalizing bases.

For the second assertion, write $v$ for the $2\times2$ magic matrix acting on the copies. Its rows are $(p,1-p)$ and $(1-p,p)$. In the free wreath product presentation each of the two copies of $C(L)$ commutes with the entries of its row of $v$. Thus $p$ is central. Setting $p=1$ gives the subgroup $L\mathbin{\widehat *}L$ with independent actions on the copies. Translation by the classical exchange sends $p$ to $1-p$. A function vanishing on the subgroup generated by the two prescribed subgroups therefore vanishes on both central summands.
\end{proof}

For a permutation $\sigma$ of the vertices of a graph $X$, denote by $T_\sigma(X)$ the standard torus obtained by Fourier transformation on its cycles, with the fixed vertices as singleton blocks. When $\sigma$ is an automorphism, it belongs to $T_\sigma(X)$. A Fourier torus obtained using any disjoint pairs is contained in some $T_\sigma(X)$ with $\sigma^2=1$. Indeed Corollary~\ref{paircomponents} identifies some of the involutions and kills others. Sending all surviving involutions to $-1$ gives the simultaneous flip $\sigma$ of their pairs. On every discarded pair the action was already trivial.

\begin{samepage}
\begin{thm}\label{branchtree}
Root a finite tree $X$ at its center, inserting a midpoint if the center is an edge. Suppose that at every vertex each isomorphism type of branch with a nontrivial rooted automorphism occurs at most twice. Then
\[
 G^+(X)=\big\langle T_\sigma(X)\ \big|\ \sigma\in G(X),\ \sigma^2=1\big\rangle .
\]
In particular the formula holds whenever $48\nmid |G(X)|$, and hence whenever $G(X)$ has order a power of $2$.
\end{thm}
\end{samepage}
\begin{proof}
Use the rooted tree recursion of van Dobben de Bruyn, Kar, Roberson, Schmidt and Zeman \cite{trees}. At a vertex, the rooted action is the dual free product over the distinct rooted branch types. A type occurring $m$ times with rooted quantum group $L$ contributes $L\wr_* S_m^+$ in its action on the $m$ copies. The parent vertex is fixed. Rooting at the center preserves the unrooted quantum action on the original vertices, with the inserted midpoint fixed when present.

We prove generation by pair tori by induction from the leaves. A rigid rooted branch has trivial quantum group by the same recursion, since its child branches are rigid and pairwise nonisomorphic. For $m$ copies of such a branch we have $S_m^+$ acting by the same magic matrix at every corresponding vertex position. For $m\geq4$ apply Theorem~\ref{perm} to the copies, lifting each chosen pair of copies to the pairs of corresponding vertices throughout those copies. For $m=2,3$ the transpositions generate $S_m=S_m^+$, and $m=1$ contributes nothing.

For a nonrigid type with $m=1$ use the induction hypothesis. For $m=2$ Proposition~\ref{combinefourier} generates the part fixing the two copies from direct sums of pair bases. The ordinary exchange of the copies belongs to the torus on their corresponding pairs. The same proposition gives the full action on the two copies and then combines all the branch types at the vertex. All the subgroups used as generators are diagonal in bases of pairs and singletons, extended over the fixed root. Discarding pairs with trivial action as above gives the displayed formula.

Finally, any nonrigid rooted branch has an involution. Somewhere in that branch there are two isomorphic child branches, and one can exchange them. If three copies of a nonrigid branch occur at one vertex of $X$, an involution in each copy together with the permutations of the three copies gives a subgroup of $G(X)$ of order $2^3\cdot 3!=48$, acting trivially outside them. This proves the numerical assertion.
\end{proof}

For example, consider the complete binary tree of height $h$. At each internal vertex we can exchange its two branches, including all their descendants. The classical group orders satisfy $a_0=1$, $a_{h+1}=2a_h^2$, hence $a_h=2^{2^h-1}$. Already at height $2$ the classical group is dihedral of order $8$. Fourier transformation on the two pairs of sibling leaves gives a torus $\widehat{\mathbb Z_2*\mathbb Z_2}$ and exchanging the two branches gives the rest of the quantum group. The theorem allows arbitrary height. Its branch condition first leaves open the tree formed by attaching three copies of a rooted cherry to a common vertex, where a cherry consists of a root and two leaves. Indeed a nonrigid rooted branch needs at least three vertices. The three cherries and their common parent give $10$ vertices, and the classical group has order $48$.

There is also a family where we can determine exactly how many pairs to put in a single Fourier basis. For a complete multipartite graph, the parts are independent sets and all edges between distinct parts are present.

\begin{samepage}
\begin{thm}\label{partfourier}
For every complete bipartite graph $X=K_{m,n}$, one Fourier torus on at most four disjoint pairs together with $G(X)$ generates $G^+(X)$. If $m\ne n$ and $m,n\geq4$, four pairs are necessary. More generally, for a complete multipartite graph with $r$ parts of pairwise distinct sizes, $2r$ pairs suffice, and $2r$ is the minimum if every part has at least four vertices.
\end{thm}
\end{samepage}
\begin{proof}
First suppose the part sizes $n_1,\ldots,n_r$ are distinct. Their vertices have distinct degrees from part to part, so every quantum automorphism preserves the parts. Between them the adjacency blocks are all ones, which intertwine any two magic matrices of the corresponding sizes. The diagonal adjacency blocks are zero. Thus
\[
 G^+(X)=S_{n_1}^+\mathbin{\widehat *}\ldots\mathbin{\widehat *}S_{n_r}^+,
 \qquad G(X)=S_{n_1}\times\ldots\times S_{n_r}.
\]
In each part take two pairs if its size is at least four, one pair for size two or three, and none for size one. By Theorem~\ref{perm} and the classical small cases, the conjugates of the chosen torus generate each factor. Independent conjugation in the parts is conjugation by $G(X)$. Proposition~\ref{combinefourier} therefore gives generation by the conjugates of a single torus, using all the selected pairs together.

If every part has size at least four and fewer than $2r$ pairs are used, some part contains at most one whole pair. Every pair crossing between parts acts trivially, since the off-part coefficients vanish. The coefficients on the selected part hence commute on this torus, and they also commute on $G(X)$. Commutation of the coefficients within that part defines a quantum subgroup, obtained by replacing its factor $S_{n_i}^+$ by $S_{n_i}$. It is proper since $n_i\geq4$, which proves the lower bound.

It remains to consider $K_{m,m}$. Its adjacency matrix has image spanned by the two part indicators. This is a copy of $\mathbb C^2$ invariant under the quantum action, and its magic matrix again has rows $(p,1-p)$ and $(1-p,p)$ since the parts have equal size. Every vertex coefficient is supported on the corresponding entry of this matrix, so $p$ is central. On $p=1$ the two parts have independent actions of $S_m^+$, generated as above. Exchanging the parts is a classical automorphism and interchanges the two central summands, which proves the claim also in this case.
\end{proof}

One can also enlarge the two-point stable color classes of Proposition~\ref{stablepairs} to three-point classes. More generally, call a partition equitable if the number of neighbors in each class is constant on every class.

\begin{samepage}
\begin{thm}\label{stablethree}
Let $X$ have an equitable partition into classes of size at most three. Let $H\subset G^+(X)$ be the quantum automorphism group preserving each class, and let $K$ be its classical subgroup. There is a $\sigma\in K$ with cycles of length at most three such that
\[
 H=\langle k T_\sigma(X) k^{-1}\mid k\in K\rangle=\langle K,T_\sigma(X)\rangle .
\]
For the stable coloring we have $H=G^+(X)$ and $K=G(X)$.
\end{thm}
\end{samepage}
\begin{proof}
For the action of $H$ the fundamental magic matrix is block diagonal on the chosen classes. Equitability gives constant row and column sums for each adjacency block. Between a pair and a triple it is zero or all ones, by counting its entries by rows and by columns. The same alternatives hold between a singleton and another class. A diagonal block is a regular simple graph on at most three vertices, hence empty or complete.

Between two different classes of the same size $d=2,3$, every remaining block is a permutation matrix $P$ or its complement $J-P$, where $J$ is the all-ones matrix. Either imposes the same equation $u_iP=Pu_j$ on the two magic matrices. Join classes linked by such a block. In each connected component choose a base class and a spanning tree. Transporting labels along the tree identifies all its magic matrices with that of the base class. The remaining relations say exactly that this matrix commutes with the permutations obtained by going around closed walks. If these generate $\Pi\subset S_d$, the quantum group on the component is the classical centralizer $C_{S_d}(\Pi)$, since $S_d^+=S_d$ for $d\leq3$. There are no relations between distinct components, so the full quantum group is their dual free product.

Each component group is trivial, cyclic of order two or three, or $S_3$. In the cyclic case take a generator, and in $S_3$ take a transposition. In each case the conjugates of the cyclic subgroup generated by this choice generate the component group. Transport the chosen permutations to all classes in their components, taking the identity in the trivial components. Their simultaneous action is an ordinary automorphism $\sigma$ of $X$. The dual free product of the chosen cyclic subgroups acts diagonally in the Fourier basis of the cycles of $\sigma$, so is contained in $T_\sigma(X)$. Conversely $T_\sigma(X)$ preserves each class since its cycles lie within the classes. The group $K$ contains the direct product of the component groups. Independent conjugation and Proposition~\ref{combinefourier} now give the formula. Finally every stable class is preserved by $G^+(X)$, as in Proposition~\ref{stablepairs}.
\end{proof}

\section{Graph symmetries beyond the tori}\label{cyclicgraphs}

Write $G_{cyc}(X)$ for the subgroup generated by all $T(F)$ with cyclic blocks. For $\sigma\in G(X)$ write $T_\sigma$ for the Fourier torus obtained from the cycles of $\sigma$, in cyclic order, including fixed points. Changing the starting point of a cycle only changes phases of its Fourier vectors. We will reduce the family defining $G_{cyc}(X)$ to one torus per classical automorphism.

\begin{samepage}
\begin{lem}\label{powerchar}
Let $\Gamma$ be a free product of finitely many finite cyclic groups modulo relations equating specified powers of their generators. There is a character $\lambda:\Gamma\to\mathbb T$ faithful on the image of each cyclic factor.
\end{lem}
\end{samepage}
\begin{proof}
Write $C_j$ for the actual cyclic subgroups in $\Gamma$ obtained as images of the factors. For each prime $p$, consider all cyclic $p$-subgroups of the $C_j$, counting equal subgroups only once. Choose a faithful character on each subgroup of order $p$. In increasing order of size extend the character chosen on the unique subgroup of index $p$ to a faithful character on the larger cyclic $p$-group. This is possible by taking a $p$-th root of a primitive root of unity. The choices agree on every inclusion because all subgroups of a cyclic $p$-group form a chain.

On each $C_j$ multiply the chosen characters on its primary subgroups. The result is faithful, since the orders of the images are relatively prime, and the characters agree on $C_i\cap C_j$ by construction. In particular every prescribed equality of powers holds for the chosen values, even when a factor has lost order in the quotient. The defining presentation now gives $\lambda$.
\end{proof}

\begin{samepage}
\begin{thm}\label{cyclicorbits}
Every cyclic-block Fourier torus of $X$ contains a classical automorphism $\sigma$ with the same vertex orbits and is contained in $T_\sigma$. Consequently
\[
 G(X)\ \subset\ G_{cyc}(X)=\langle T_\sigma\mid \sigma\in G(X)\rangle
 \ \subset\ G^+(X)_{tor}.
\]
The vertex orbits of $G_{cyc}(X)$ are exactly the classical orbits.
\end{thm}
\end{samepage}
\begin{proof}
By Theorem~\ref{fouriergraph} the cyclic-block torus has precisely the presentation of Lemma~\ref{powerchar}. Evaluate its magic matrix at the character $\lambda$. This gives a classical automorphism $\sigma$ because the matrix is magic and commutes with $d$. On an original block of length $n$ write $g$ for the generator, $m$ for its actual order, and $w=e^{2\pi i/n}$. In the point basis the coefficient from $y$ to $x$ is
\[
 u_{xy}=\frac1n\sum_{k=0}^{n-1} w^{(x-y)k}g^k.
\]
Grouping terms with the same $k$ modulo $m$ shows that this is nonzero exactly when $x-y$ is divisible by $n/m$. Indeed the surviving terms are a nonzero linear combination of distinct elements of $\Gamma$. These residue classes are the quantum orbits. Since $\lambda(g)$ has order $m$, evaluating the block gives a translation of order $m$, with exactly those cycles.

The restricted matrix on each such cycle is circulant. Consequently the Fourier basis in the cyclic order given by $\sigma$ diagonalizes it, and our original torus lies in $T_\sigma$. Conversely $T_\sigma$ is one of the allowed tori and contains $\sigma$. This proves the formula. Finally each classical orbit indicator is fixed by every cyclic-block torus, since it is constant on the cycles just found. It is therefore fixed by their join. The reverse orbit inclusion follows from $G(X)\subset G_{cyc}(X)$.
\end{proof}

For small classical orbits the orbit obstruction is the only one. We can compute the subgroup generated by all cyclic Fourier tori even when it is proper.

\begin{samepage}
\begin{cor}\label{smallorbits}
Suppose every orbit of $G(X)$ has size at most three. Then $G_{cyc}(X)$ is the quantum subgroup of $G^+(X)$ universally preserving each classical orbit. It is generated by $G(X)$ and one $T_\sigma(X)$ with $\sigma\in G(X)$. In particular, we have
\[
 G_{cyc}(X)=G^+(X)
\]
if and only if the classical and quantum vertex orbits coincide.
\end{cor}
\end{samepage}
\begin{proof}
The classical orbit partition is equitable, since an automorphism carrying one vertex to another gives a bijection of their neighbors in each orbit. For this partition the groups $H,K$ of Theorem~\ref{stablethree} have $K=G(X)$. That theorem gives $H\subset G_{cyc}(X)$, while Theorem~\ref{cyclicorbits} puts every cyclic Fourier torus in $H$. Finally $H=G^+(X)$ exactly when all classical orbit indicators are fixed by the full quantum action. Equivalently, no quantum orbit joins two classical orbits.
\end{proof}

\begin{samepage}
\begin{cor}\label{asymgraph}
On an asymmetric graph every cyclic-block Fourier torus is trivial. There are finite simple graphs $X$ for which $G_{cyc}(X)=1$ and a single Fourier torus with finite abelian blocks equals the nontrivial group $G^+(X)$.
\end{cor}
\end{samepage}
\begin{proof}
For an asymmetric graph the only $T_\sigma$ in Theorem~\ref{cyclicorbits} is the trivial diagonal torus. Van Dobben de Bruyn, Roberson and Schmidt \cite{drs} construct asymmetric graphs whose full quantum group is the dual of a nontrivial perfect group. By Theorem~\ref{fouriergraph} this whole group dual lies in one block Fourier torus of itself, giving equality. Their examples include a graph with quantum group $\widehat{A_8}$.
\end{proof}

There is a second way to see the failure of cyclic Fourier liberation. Lupini, Man\v cinska and Roberson \cite{lmr} give graphs that are quantum vertex-transitive and have several classical vertex orbits. Theorem~\ref{cyclicorbits} puts every cyclic Fourier torus inside the subgroup preserving each of those orbits, so their join is proper. At the opposite extreme, for a uniformly random labelled graph the classical group is almost surely trivial as the size grows, and the same follows at once for all cyclic-block tori. Triviality of the full quantum group is the stronger random graph theorem proved in \cite{lmr}.

The following construction exhibits the missing Fourier blocks explicitly, using the system of involutions in $A_7$ from \cite{drs}.

Let $D$ be the set of double transpositions in $A_7$, and let $\mathcal L$ be the set of Klein four subgroups. There are $105$ elements of $D$. An element $(ab)(cd)$ belongs to one Klein four group on $\{a,b,c,d\}$ and to three more obtained by choosing a transposition $(ef)$ on the remaining three letters and adjoining $(ab)(ef)$. These exhaust the possibilities by commutation with $(ab)(cd)$. Each $L\in\mathcal L$ contains three elements of $D$, so $|\mathcal L|=140$.

Over each $L$ put four vertices, labelled by the characters $\chi\in\widehat L$. If $L\cap M=\{1,h\}$ with $L\ne M$, join $(L,\chi)$ to $(M,\rho)$ precisely when $\chi(h)=\rho(h)$. These are all the edges so far. The following figure shows the edges between two intersecting blocks, with each column ordered by the value at $h$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.49cm,baseline=(current bounding box.center)]
\foreach \i/\j in {3/3,3/2,2/3,2/2,1/1,1/0,0/1,0/0}
 {\draw[black!65] (0,\i)--(2.1,\j);}
\foreach \i in {0,1,2,3}{\fill[teal!80!black] (0,\i) circle (2.1pt);
 \fill[teal!80!black] (2.1,\i) circle (2.1pt);}
\node[left] at (-.10,2.5) {$+1$};\node[left] at (-.10,.5) {$-1$};
\node[right] at (2.20,2.5) {$+1$};\node[right] at (2.20,.5) {$-1$};
\node[above] at (0,3.2) {$\widehat L$};\node[above] at (2.1,3.2) {$\widehat M$};
\end{tikzpicture}
\end{center}
To distinguish the blocks in an ordinary uncolored graph, number them from $0$ to $139$ in any order. Add a path $b_0,\ldots,b_7$. Join each of the four vertices above block number $k$ to $b_i$ when bit $i$ of $k$ is one, with bit zero the least significant. Call the resulting graph $X_7$.

\begin{samepage}
\begin{thm}\label{kleinexample}
The graph $X_7$ is connected and simple, with $568$ vertices and $6967$ edges. Its classical group and all its cyclic-block Fourier tori are trivial. Its full quantum group is the single torus for the Fourier matrix consisting of $140$ Klein four blocks and $8$ singleton blocks. Its discrete group has the presentation
\[
 \Gamma_7=\big\langle g_h\ (h\in D)\ \big|\ g_h^2=1,\quad
            g_h g_k=g_{hk}\ \text{if } h\ne k,\ hk=kh\big\rangle
\]
and maps onto $A_7$ by $g_h\to h$.
\end{thm}
\end{samepage}
\begin{proof}
A vertex above $L$ has $18$ neighbors in the four-point blocks. Each of the three $h\in L-\{1\}$ gives three other blocks and two neighbors in each. Its final degree is $18+s_2(k)$ over block $k$, with maximum $25$ at $k=127$. The path vertices have degrees $281,282,274,274,258,258,258,49$, in order. Degree is preserved by a magic matrix commuting with adjacency, since the degree vector is $d1$. Thus the path is invariant and its last vertex fixed. The restriction commutes with path adjacency, so successive neighbors starting at this endpoint are fixed as well. The neighbors of each $b_i$ among the other vertices now form an invariant set. The eight bits distinguish all the blocks, which are therefore invariant. Every block of positive index meets the path by an edge from each of its vertices. Each vertex of block zero has a neighbor in another block, so $X_7$ is connected. The count of edges is $560\cdot18/2+4\sum_{k=0}^{139}s_2(k)+7=6967$, with $s_2(k)$ the number of ones in $k$.

On $\widehat L$ let $f_{L,h}(\chi)=\chi(h)$, and let $1_L$ denote the constant function on the block. For $L\cap M=\{1,h\}$ the adjacency from $\widehat M$ to $\widehat L$ has matrix
\[
 D_{LM}=\tfrac12\big(1_L1_M^t+f_{L,h}f_{M,h}^t\big).
\]
It intertwines the two block actions. Its product with its adjoint has range $\operatorname{span}(1_L,f_{L,h})$. The constant is fixed, so the orthogonal line $\mathbb C f_{L,h}$ is invariant. Every $h\in L-\{1\}$ occurs in another block, hence the four character lines diagonalize the entire action on $\widehat L$. Moreover $D_{LM}f_{M,h}=2f_{L,h}$, so the weights on the two displayed lines coincide. Multiplication on a block gives $g_hg_k=g_{hk}$ within $L$. Conversely these relations define actions on all blocks, and the displayed matrices intertwine them. Edges to the fixed path use only the block constants and impose no further relations. This proves the presentation and identifies the embedded torus.

The map $g_h\to h$ is onto because the double transpositions form a nontrivial conjugacy class in the simple group $A_7$. For classical automorphisms abelianize the presentation. A character is a choice $x_h\in\mathbb F_2$ with $x_h+x_k+x_{hk}=0$ on every Klein four block. The $140$ by $105$ binary incidence matrix has column rank $105$, as also follows from the perfectness theorem for this very system in \cite{drs}. The accompanying computation checks this by binary row reduction. Thus the classical group is trivial, and Theorem~\ref{cyclicorbits} gives the assertion about cyclic Fourier blocks.
\end{proof}

The perfect-group construction and its use for asymmetric graphs are due to \cite{drs}. They identify this particular solution group by computation as the triple cover of $A_7$, of order $7560$. The quotient onto $A_7$ already suffices for our argument. The four-point Fourier matrix in our graph is $F_2\otimes F_2$ on each block. This illustrates the difference between the character table of a product group and the direct sum used when putting blocks on disjoint vertex sets.

We now allow every finite abelian Fourier block and every labelling of the vertices. By Theorem~\ref{fouriergraph} their join is $G^+(X)_{tor}$. To show that this can still be a proper subgroup, we will construct an ordinary graph with two distinguished vertices. Its quantum group can exchange them. Every torus fixes them both.

The starting point is an incidence problem over $\mathbb F_3$. Orient the $16$ edges of $K_{4,4}$ from left to right and let $B$ be the incidence matrix, with entries $-1$ at the source and $1$ at the target. Take $b$ equal to $1$ at one vertex and $0$ at the other seven. The equations $Bt=b$ have no solution, since adding them gives $0=1$. They do, however, have an operator solution. Indeed $K_{4,4}$ has minimum degree $4$ and girth $4$, so the result of Slofstra and Zhang \cite{sz} provides unitaries $U_e$ on a nonzero Hilbert space with
\[
 U_e^3=1,\qquad [U_e,U_f]=0\ \ (e,f\text{ incident at }v),\qquad
 \prod_{e\ni v} U_e^{B_{ve}}=w^{b_v}1,\qquad w=e^{2\pi i/3}.
\]
The Hilbert space may be infinite dimensional. The universal coordinate algebra of $G^+(X)$ permits such a representation. Atserias et al.\ \cite{amrssv} use binary systems to construct quantum isomorphisms. For connected graphs, Lupini, Man\v cinska and Roberson \cite{lmr} characterize quantum isomorphism by a quantum orbit meeting both components of the disjoint union. We use a ternary system and two distinguished vertices to exclude all tori from the exchange.

Build two sheets, indexed by $s=0,1$. Each sheet has a distinguished vertex $a_s$. For an edge $e$ put three copies of $\mathbb F_3$ on each sheet, with vertices $(e,j,t)$ for $j=0,1,2$ and $t\in\mathbb F_3$. Join consecutive vertices in the following chain, for each $e,t$:
\[
 (e,0,t)\ \longleftrightarrow\ (e,1,t)\ \longleftrightarrow\ (e,2,t)\ \longleftrightarrow\ (e,0,t+1).
\]
These are three perfect matchings between different classes. Their composition specifies the cyclic order on the main copy $j=0$, using only undirected edges. At each vertex $v$ of $K_{4,4}$ put the $27$ local assignments
\[
 R_{v,s}=\left\{x\in\mathbb F_3^{\{e:e\ni v\}}\ \middle|\ 
                         \sum_{e\ni v} B_{ve}x_e=s b_v\right\}.
\]
Join $x\in R_{v,s}$ to $(e,0,x_e)$ for every $e\ni v$. Finally join $a_s$ to every other vertex of its sheet, and join $a_0$ to $a_1$. For the moment use one color for the pair $a_0,a_1$, one for each $(e,j)$, and one for each $v$, the same on both sheets. This gives $57$ colors and $722$ vertices. Write $H$ for the color-preserving quantum automorphism group of this graph.

\begin{samepage}
\begin{prop}\label{operatorswap}
The two distinguished vertices belong to the same $H$-orbit. Every classical color-preserving automorphism fixes them individually.
\end{prop}
\end{samepage}
\begin{proof}
A classical automorphism exchanging them must send the whole first sheet to the second, by their neighborhoods and the colors. On each main edge class its bijection commutes with the cyclic order and hence is $x\to x+t_e$. The zero assignment at each $v$ must go to the assignment with coordinates $t_e$ at $e\ni v$. This would give $Bt=b$.

For the quantum assertion write $P_e(t)$ for the spectral projection of $U_e$ at $w^t$. At $v$ the projections commute and give the joint projections
\[
 P_v(h)=\prod_{e\ni v}P_e(h_e).
\]
They sum to $1$ and vanish unless $\sum_{e\ni v}B_{ve}h_e=b_v$. Define a matrix $W$ from the first sheet to the second, diagonal by color. Its distinguished entry is $1$. On each of the three copies over $e$ use $W_e(y,x)=P_e(y-x)$, and from $R_{v,0}$ to $R_{v,1}$ use $W_v(y,x)=P_v(y-x)$. Each block is magic, by orthogonality and the sum of the spectral projections. The three matchings intertwine the edge matrices since translating $x,y$ together preserves $y-x$.

For the edges recording an assignment, write $D_s(x,t)=1_{x_e=t}$ from the $e$-class to the $v$-class on sheet $s$. We have
\[
 (W_vD_0)(y,t)=\sum_{x\in R_{v,0},\,x_e=t}P_v(y-x)
               =P_e(y_e-t)=(D_1W_e)(y,t).
\]
The middle equality is the marginal identity for commuting spectral projections. Unitarity gives the corresponding equation for the transposed adjacency blocks. The edges at the distinguished vertices use only the row and column sums. Thus $W$ intertwines the two sheet adjacencies. The magic matrix with off-diagonal blocks $W,W^t$ in the respective directions and zero diagonal blocks also commutes with the edge $a_0a_1$. It represents the universal coordinate algebra with the coefficient from $a_0$ to $a_1$ equal to $1$.
\end{proof}

Roberson and Schmidt \cite{rs} identify the quantum groups of their binary colored graphs with duals of homogeneous solution groups. Here the ternary relations determine the subgroup fixing the two distinguished vertices. Let $\Lambda$ be generated by $h_e$ for the $16$ edges, with $h_e^3=1$, with $h_eh_f=h_fh_e$ for incident edges, and with $\prod_{e\ni v}h_e^{B_{ve}}=1$ at each vertex. These are the homogeneous incidence relations.

\begin{samepage}
\begin{prop}\label{oddstabilizer}
The pointwise stabilizer $K$ of $a_0,a_1$ in $H$ is the group dual $\widehat{\Lambda*\Lambda}$. Its vertex representation diagonalizes by Fourier transformation on each individual sheet, and every weight occurring on vertices has order dividing $3$.
\end{prop}
\end{samepage}
\begin{proof}
Fixing $a_0,a_1$ preserves their neighbors on each sheet and hence all the individual classes. On the main copy over $e$, the magic block commutes with the translation $t\to t+1$ by the three matchings. The Fourier lines therefore have weights $1,h_e,h_e^2$ since $(w^t)^3=1$. The matchings give identical actions on the other two copies.

For $e\ni v$ the incidence block pulls $w^t$ back to $w^{x_e}$ on $R_{v,s}$. Thus $w^{x_e}$ has weight $h_e$ there. These functions are commuting unitaries on the class and generate its function algebra. Comparing products in both orders gives commutation of their weights, and taking their product with exponents $B_{ve}$ gives the scalar $w^{sb_v}$, hence the homogeneous relation at $v$. Their monomials span all functions on $R_{v,s}$ and are the Fourier characters up to scalar after choosing an origin. All the weights on this class have order dividing $3$.

Conversely these relations define the grading on each class: the exponents of the coordinate functions on the affine hyperplane are taken modulo the span of the row $(B_{ve})_{e\ni v}$, and the corresponding weight product is $1$. These gradings respect the matchings and the pullbacks $D_s$. They preserve counting measure and hence also intertwine $D_s^t$. The star edges impose only preservation of the constants and there is no relation between the two sheet actions once the distinguished vertices are fixed. Their free product therefore gives the stated group dual.
\end{proof}

Why can no group dual exchange the sheets? The difference between their indicators has order $2$, while all weights in the stabilizer have order dividing $3$. The following observation explains how to recover a classical permutation from these two facts.

\begin{samepage}
\begin{lem}\label{oddsign}
Let $\mathbb C^I$ be graded by a discrete group $\Gamma$ generated by the support. Suppose a function $s:I\to\{1,-1\}$ is homogeneous of degree $z\ne1$. Then $z$ is a central involution. Suppose further that, after passing to $\Gamma/\langle z\rangle$, every degree occurring in $\mathbb C^I$ has order dividing the same odd integer $m$. There is a permutation of $I$ sending $s$ to $-s$, commuting with every grading-preserving linear operator and fixing every function of degree one.
\end{lem}
\end{samepage}
\begin{proof}
We have $z^2=1$ since $s^2=1$. Multiplication by $s$ takes every nonzero homogeneous $f$ of degree $h$ to a nonzero function. Since $sf=fs$, its degree is both $zh$ and $hz$. This proves centrality. For each occurring $h$, we have $h^m\in\{1,z\}$. Define $L$ on the space of degree $h$ by multiplication by $+1$ when $h^m=1$ and by $-1$ when $h^m=z$.

If homogeneous functions of degrees $h,k$ have nonzero product, commutativity forces $hk=kh$. Hence $(hk)^m=h^mk^m$, so $L$ respects their product. A zero product imposes no condition. Inversion preserves the sign, so $L$ is a unital $*$-automorphism, its own inverse, and thus a permutation on functions. It is scalar on each degree space and is the identity in degree one. Finally $z^m=z$ gives $L(s)=-s$.
\end{proof}

\begin{samepage}
\begin{thm}\label{oddtorus}
There is a connected finite simple ordinary graph $Y$ on $836$ vertices for which
\[
 G^+(Y)_{tor}=\widehat{\Lambda*\Lambda}\ \subsetneq\ G^+(Y).
\]
The subgroup on the left is the pointwise stabilizer of two vertices in the same quantum orbit and is itself one Fourier torus with finite abelian blocks. The classical automorphism group of $Y$ is $\mathbb Z_3^{18}$.
\end{thm}
\end{samepage}
\begin{proof}
First work on the colored graph. Restrict its action to a group dual, so that functions on its vertices are graded by a group $\Gamma$ generated by the support. On the distinguished pair the difference $f=1_{a_0}-1_{a_1}$ is homogeneous, say of degree $z$, since the sum is fixed and its orthogonal complement in this pair is a line. If $z=1$ both vertices are fixed. Otherwise apply adjacency $d$ to $f$. Off the pair, $df$ is $1$ throughout the first sheet and $-1$ throughout the second. Since the indicator of the pair is fixed, the function
\[
 s=f+(1-1_{\{a_0,a_1\}})df
\]
is homogeneous of degree $z$ and takes just these two signs on the sheets. Lemma~\ref{oddsign} gives centrality of $z$. The coarsened grading modulo $z$ fixes the pair pointwise, so its action factors through $K$. Its degrees on vertices are images of the weights in Proposition~\ref{oddstabilizer}, hence have order dividing $3$. The lemma with $m=3$ gives a classical permutation exchanging the sheets. It fixes the color indicators and commutes with $d$, contradicting Proposition~\ref{operatorswap}. Thus every group dual lies in $K$. Conversely $K$ is itself a group dual. In its indicated Fourier basis any diagonal action fixes the distinguished vertices, so $K$ is the full Fourier torus in that basis. Proposition~\ref{operatorswap} gives properness.

Roberson and Schmidt \cite{rs} remove colors by attaching paths. Here one subdivided path suffices. For each color $i$ attach a vertex $c_i$ to every vertex of that color. Put the $57$ vertices $c_i$ in a path, subdivide each edge of the path once, and add a single leaf at $c_1$. The resulting graph $Y$ is connected and simple. Every original vertex has degree at least $3$, as does each $c_i$ since every color had at least two vertices. The only degree-one vertex is the new leaf and its neighbor $c_1$ is fixed. The degree-two vertices are precisely the subdividing vertices. From $c_1$ its only degree-two neighbor is fixed, and then the other neighbor of that vertex is fixed as well. Continuing along the path fixes every added vertex. These deductions hold for quantum automorphisms: degree classes are invariant, and the indicator of a unique neighbor in an invariant set is the product of its set indicator with $d1_{\{x\}}$ for a fixed $x$. Intersecting the neighborhood of $c_i$ with the original vertices now recovers its color. Conversely every color-preserving quantum automorphism extends by fixing the added vertices. Thus $G^+(Y)=H$ with the original representation enlarged by fixed points. There are $722+57+56+1=836$ vertices. The accompanying edge list has $3572$ edges. Finally all classical automorphisms lie in $K$. Its characters are independent on the two free factors, and on each factor they are the circulations $Bt=0$ over $\mathbb F_3$. The incidence matrix of the connected graph $K_{4,4}$ has rank $7$ (delete one row and use a spanning tree), so each sheet contributes $16-7=9$ independent parameters.
\end{proof}

The failure here concerns generation. The graph still has nonclassical group-dual symmetry. Indeed $\Lambda$ maps onto $\mathbb Z_3$ by using a nonzero circulation on a four-cycle of $K_{4,4}$ for the generator exponents. Thus $K$ contains $\widehat{\mathbb Z_3*\mathbb Z_3}$. The weaker question, whether quantum symmetry of an ordinary graph always implies the presence of some nonclassical group dual, remains a separate problem. For quantum vertex spaces even this weaker assertion can fail.

\section{From graphs to quantum graphs}\label{quantumgraphs}

Following \cite{033}, take a finite quantum space $V$ with algebra $B=C(V)=\bigoplus_j M_{n_j}(\mathbb C)$ and canonical trace $\psi(x)=\sum_j n_j\operatorname{Tr}(x_j)$. A quantum graph $X=(V,d)$ is given by a linear map $d:B\to B$. The quantum group $G^+(X)$ is universal for trace-preserving $*$-coactions on $B$ commuting with $d$, and $G(X)$ is the group of ordinary $*$-automorphisms commuting with $d$. On this space multiplication is part of the Fourier computation.

\begin{prop}\label{graphgradings}
Group-dual subgroups of $G^+(X)$ correspond to discrete group gradings of $B$ whose support generates the group and for which $d(B_g)\subset B_g$. Here the grading respects the unit, multiplication and involution.
\end{prop}
\begin{proof}
Write the coaction on $B_g$ as $x\to x\otimes g$. Coassociativity and linear independence of group elements give the grading, and the intertwining condition gives precisely the stated invariance. Conversely such a grading defines a coaction. The canonical trace is $\operatorname{Tr}(L_x)$, where $L_x$ is left multiplication on $B$. For $x\in B_h$ with $h\ne1$, the map $L_x$ sends $B_g$ into $B_{hg}$ and has zero trace. This proves trace preservation. The support generates exactly when the coefficients generate the group algebra.
\end{proof}

In particular one can compute a standard torus in any orthonormal basis $f_i$ of $L^2(B,\psi)$. Write $f_if_j=\sum_k m^k_{ij}f_k$, $1=\sum_i e_i f_i$, $f_i^*=\sum_j s_{ji}f_j$ and $df_i=\sum_j d_{ji}f_j$. Its group is generated by the degrees $g_i$ with relations determined by the four coefficient arrays, as follows.
\[
\begin{array}{ll}
 m^k_{ij}\ne0\ \Longrightarrow\ g_i g_j=g_k,&
 e_i\ne0\ \Longrightarrow\ g_i=1,\\
 s_{ji}\ne0\ \Longrightarrow\ g_j=g_i^{-1},&
 d_{ji}\ne0\ \Longrightarrow\ g_j=g_i .
\end{array}
\]
Indeed these conditions give a grading by taking the span of basis vectors with each degree. Conversely they hold in the universal diagonal coaction by coefficient comparison. Every torus has an orthonormal basis of homogeneous vectors.

For the quantum square of \cite{033}, the vertex algebra is $M_2(\mathbb C)$ and $d(x)=\sigma_x x\sigma_x+\sigma_z x\sigma_z$, in Pauli notation. Its eigenvalues on $1,\sigma_x,\sigma_y,\sigma_z$ are $2,0,-2,0$. The quantum automorphism group of $M_2$ with its canonical trace is $SO_3$, acting by rotations on the traceless self-adjoint matrices. The rotations commuting with $d$ preserve the unoriented $y$-axis and form $O_2$. Thus the ordinary square and this quantum square have quite different answers to toral liberation. For the twisted tetrahedron of \cite{036}, on the same algebra, $d(x)=2\operatorname{Tr}(x)1-x$. Here every rotation survives, and $G(X)=G^+(X)=SO_3$.

\begin{samepage}
\begin{thm}\label{solidorbits}
For the standard twisted icosahedron and dodecahedron $X$ one has
\[
 G(X)=G^+(X)_{tor}=A_4\times\mathbb Z_2
 \quad\subsetneq\quad G^+(X)=A_5^\theta\times\mathbb Z_2 .
\]
In particular these quantum graphs have nonclassical symmetry although all their group-dual subgroups are classical.
\end{thm}
\end{samepage}
\begin{proof}
By \cite{036} the two vertex algebras are $M_2(\mathbb C)^{\oplus3}$ and $M_2(\mathbb C)^{\oplus5}$. Their common quantum symmetry group is as displayed, where $A_5^\theta$ is the Klein four twist and has classical group $A_4$. By \cite{031} every group-dual subgroup of $A_5^\theta$ is classical. In any group-algebra quotient of the product, the image of each Hopf algebra factor is again a group algebra, by slicing its coproduct at individual group elements. The first image is therefore commutative and factors through $C(A_4)$, and the second already comes from $C(\mathbb Z_2)$. The images commute with each other, so the torus lies in $A_4\times\mathbb Z_2$. Conversely this classical subgroup is generated by its cyclic subgroups. Its order is $24$, whereas the full quantum group has order $120$.
\end{proof}

The vertex algebras in this proof can be seen on the two ordinary solids. Let $R_x,R_y,R_z$ be the half-turns about the coordinate axes in the standard realization of \cite{036}. Together with the identity they form the Klein four group $V$. Every $V$-orbit has four vertices. On the orbit of $i$, an equivariant matrix-valued function $f$ is determined by its value $a=f(i)$. Its values at $i,R_xi,R_yi,R_zi$, in that order, are
\[
 \big(a,\ \sigma_x a\sigma_x,\ \sigma_y a\sigma_y,\ \sigma_z a\sigma_z\big),
\]
where $\sigma_x,\sigma_y,\sigma_z$ are the Pauli matrices. Any $a\in M_2(\mathbb C)$ occurs, and we can choose it independently for each orbit. The three orbits of the icosahedron and the five of the dodecahedron give the two changes of vertex algebra under twisting,
\[
 \mathbb C^{12}\ \xrightarrow{\ \text{twist}\ }\ M_2(\mathbb C)^{\oplus3},
 \qquad
 \mathbb C^{20}\ \xrightarrow{\ \text{twist}\ }\ M_2(\mathbb C)^{\oplus5}.
\]
The adjacency operator still sums the values of $f$ over the neighbors of $i$, with five matrix terms for the icosahedron and three for the dodecahedron.

Undoing the Klein twist restores the ordinary solids with classical group $A_5\times\mathbb Z_2$. A twist can thus repair toral generation for both of these examples. For arbitrary quantum graphs even that remedy can fail. The Cayley construction of \cite{033} gives $G^+(X)=K$ on $B=C(K)$ whenever $d=(\varphi\otimes\mathrm{id})\Delta$ generates the convolution operators as a $C^*$-algebra. Such a generator exists for every finite quantum group $K$. For the undirected quantum Frucht theorem see Brannan, Gromada, Matsuda, Skalski and Wasilewski \cite{bgmsw}. Taking $K$ to be the Kac--Paljutkin group gives a quantum graph in the arbitrary-adjacency sense above whose full group has no torally generated unitary dual $2$-cocycle twist, by Proposition~\ref{finitebad}.

\phantomsection
\end{document}